\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Reg}{\mathcal{R}}            
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\cG}{G^{\mathsf c}}           
\newcommand{\pair}{\mathcal P}            
\newcommand{\simple}{\mathcal S}          
\newcommand{\QQ}{\mathbf Q}               
\newcommand{\Om}{\Omega}                  
\newcommand{\fail}{\dagger}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\cm}{\mathsf m}               
\newcommand{\cf}{\mathsf r}
\newcommand{\wt}[1]{\lvert #1\rvert_\tau}
\newcommand{\df}{!!}
\DeclareMathOperator{\Col}{Col}

\newcommand{\RU}[1]{\cite[#1]{RU}}
\newcommand{\BD}[1]{\cite[#1]{BD}}
\newcommand{\OF}[1]{\cite[#1]{OF}}

\newcommand{\bias}{\varrho}               
\newcommand{\Deg}{\mathcal D}             
\newcommand{\cA}{\mathcal A}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\leanfolder}{\leanname{random-unions/lean}}
\newcommand{\leanabstract}{The existence of the chain, the theorem on two degrees and these consequences have been verified in Lean~4.}
\newcommand{\leanavailability}{The code is in the folder \leanfolder{} of the repository \leanrepository{}, together with that of \cite{RU}, on which it depends. The statements are collected in the file \leanname{Challenge.lean}, which imports only Mathlib. In that folder Theorem~\ref{thm:pair} is called Theorem~1, as in version~1 of this article. The chain and its consequences are proved in two libraries of the same folder, \leanname{RegularChain} and \leanname{RegularSperner}.}
\newcommand{\leanaudit}{The formal statement of Theorem~\ref{thm:pair} has been compared with the conjecture of \cite{GIM}, in a wording recorded from that article, by an AI agent that did not write it; this agent read the statement and did not compile the code. The three partial statements have been compared with this text in the same way. For version~1, the part of the development that is used, including the parts taken from the earlier articles, was recompiled from scratch, file by file, and a script checked that the statements of \leanname{Challenge.lean} are those that are proved. The script \leanname{check.sh} in the same folder repeats these checks and lists the axioms that are used. For the chain, an AI agent that did not write the code recompiled the files of \leanname{RegularChain}, but not the libraries which they import. It also restated Theorem~\ref{thm:chain} in its own words, without any definition of the library, and derived this statement in Lean from the formal theorem. The same agent recompiled the files of \leanname{RegularSperner}, again without the libraries which they import. It restated Corollary~\ref{cor:sperner} without any definition of the library, and derived this statement from the formal theorem. For Corollary~\ref{cor:drops} it derived only a consequence, the bound for a single pair of consecutive degrees, with the definitions of the library.}
\newcommand{\leanaxioms}{They use only the standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}.}

\pdftrailerid{}
\hypersetup{pdftitle={Nested couplings of random regular graphs of all degrees},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}
\raggedbottom

\title[Nested couplings of random regular graphs]{Nested couplings of random regular graphs\\ of all degrees}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Let $\mu_d$ be the uniform law on the $d$-regular graphs with $N$ labelled vertices. We construct random graphs $G_d$, one for each degree, on one probability space, such that each $G_d$ has exactly the law $\mu_d$ and, with probability $1-o(1)$, all the inclusions $G_2\subset G_3\subset\dots\subset G_{N-3}$ hold at once if $N$ is even, and $G_2\subset G_4\subset\dots\subset G_{N-1}$ if $N$ is odd. For even $N$ the degrees $1$ and $N-2$ cannot be added. From degree $K$ to degree $N-1-K$ the chain fails with probability $O(K^{-\omega})$, uniformly in $N$, for an absolute constant $\omega>0$; there, outside an event of probability $O(K^{-\omega})$, it is obtained from a random $K$-regular graph by adding random perfect matchings ($2$-factors for odd $N$) one after the other. For two degrees, such couplings were conjectured by Gao, Isaev and McKay; we include our earlier proof of their conjecture. As consequences we obtain an asymptotic LYM inequality and a Sperner theorem for regular graphs ordered by inclusion: an antichain has at most $(1+o(1))\max_dR_d$ elements, where $R_d$ is the number of $d$-regular graphs. Degrees that are not bounded are treated by means of estimates from earlier preprints of the author. \leanabstract
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Binomial random graphs are nested in an obvious way. Attach to every pair of vertices an independent uniform number in $[0,1]$ and let $G(N,p)$ consist of the pairs whose number is at most $p$. For $p\le p'$ this gives $G(N,p)\subset G(N,p')$, always.

For regular graphs there is no such construction. Let $\mu_d=\mu_{N,d}$ be the uniform law on the $d$-regular simple graphs with vertex set $[N]=\{1,\dots,N\}$; such graphs exist if and only if $0\le d\le N-1$ and $Nd$ is even. Regular graphs of different degrees are not produced by a common random object, and a random $d_2$-regular graph has in general many $d_1$-regular spanning subgraphs, whose number depends on the graph. Can one nevertheless construct, on one probability space, random regular graphs of \emph{all} degrees, each of them exactly uniform, that increase with the degree?

Gao, Isaev and McKay \cite[Conjecture~1.2]{GIM} asked this for two degrees at a time. They conjectured that the answer is positive, apart from two pairs of degrees. We prove that it is positive for all degrees at once, apart from the same two steps.

\begin{maintheorem}[all degrees at once]\label{thm:chain}
There are numbers $p_N\to0$ and, for every $N$ large enough, random graphs $G_d$ on $[N]$, defined on one probability space, one for each degree $d$ below, such that each $G_d$ has exactly the law $\mu_d$ and, with probability at least $1-p_N$,
\begin{align*}
 G_2\subset G_3\subset G_4\subset\dots\subset G_{N-3}\qquad&\text{if $N$ is even},\\
 G_2\subset G_4\subset G_6\subset\dots\subset G_{N-1}\qquad&\text{if $N$ is odd}.
\end{align*}
\end{maintheorem}

For odd $N$ all the degrees are even, and $G_{N-1}=K_N$ is the complete graph. The empty graph $G_0$ and, for even $N$, the complete graph $G_{N-1}$ can be added at no cost. So the only degrees that are missing are $1$ and $N-2$, when $N$ is even. They cannot be included, as we explain below.

We give no speed for $p_N$. The reason is that we have none for bounded degrees. Away from the two ends of the interval of degrees there is one. Put $b=\lfloor N^{1/200}\rfloor$; the exponent $1/200$ comes from \cite{BD} and has no special meaning.

\begin{maintheorem}[away from the ends]\label{thm:rate}
There are absolute constants $\omega\in(0,\frac14)$, $C$ and $N_0$ such that the following holds for every $N\ge N_0$ and every integer $K$ with $3\le K\le(N-1)/2$ and $NK$ even. There are random graphs $G_d$, one for each $d$ with $K\le d\le N-1-K$ and $Nd$ even, such that $G_d$ has exactly the law $\mu_d$ and
\[
 \PP(G_d\subset G_{d'}\text{ for all }d\le d')\ge1-\delta_{N,K},\qquad
 \delta_{N,K}=\begin{cases}C\,(K^{-1/2}+b^{-\omega})&\text{if }K\le b,\\ C\,K^{-\omega}&\text{if }K>b.\end{cases}
\]
In particular $\delta_{N,K}\le2C\,K^{-\omega}$, which does not depend on $N$.
\end{maintheorem}

For two degrees, the excluded steps cost only the two pairs themselves.

\begin{maintheorem}[two degrees; conjecture of Gao, Isaev and McKay]\label{thm:pair}
For every $\eps>0$ there is $N_0$ such that the following holds for every $N\ge N_0$. Let $0\le d_1\le d_2\le N-1$ be integers such that $Nd_1$ and $Nd_2$ are even and
\[
 (d_1,d_2)\ne(1,2),\qquad(d_1,d_2)\ne(N-3,N-2).
\]
Then there is a pair of random graphs $(G_1,G_2)$ on $[N]$ such that $G_1$ has law $\mu_{d_1}$, $G_2$ has law $\mu_{d_2}$ and
\[
 \PP(G_1\subset G_2)\ge1-\eps .
\]
\end{maintheorem}

This is Conjecture~1.2 in the arXiv version of \cite{GIM} and Conjecture~2 in the journal version. There $d_1$ and $d_2$ are functions of $N$ and the conclusion is that $\PP(G_1\subset G_2)=1-o(1)$. This is equivalent to Theorem~\ref{thm:pair}: if the theorem failed for some $\eps$, there would be a bad pair of degrees for infinitely many $N$, and these pairs would contradict the conjecture. The number $N_0$ depends only on $\eps$. We give no estimate for it. Theorem~\ref{thm:pair} was proved in the first version of this article. Theorem~\ref{thm:chain} contains it for all pairs of degrees different from $1$ and $N-2$, but its proof uses the case of consecutive bounded degrees.

\subsection*{Changes from version 1}
Version~1 (\href{https://doi.org/10.5281/zenodo.25899620}{doi:10.5281/zenodo.25899620}) proved Theorem~\ref{thm:pair}, which was its Theorem~1, and said that the method was useless for a chain of unbounded length, because the errors add up. This was too pessimistic. They do add up, but if one moves from each degree to the next one, and corrects both graphs at every step, their sum converges. This gives Theorems~\ref{thm:chain} and~\ref{thm:rate}. Sections~\ref{sec:chain}, \ref{sec:process} and~\ref{sec:order} are new, and so are Theorems~\ref{thm:process} and~\ref{thm:lym} and their corollaries. The remarks of Section~\ref{sec:remarks}, the introduction and Section~\ref{sec:formal} have been revised. The proof of Theorem~\ref{thm:pair} (Sections~\ref{sec:tools} to~\ref{sec:assembly}) is unchanged.

\subsection{The chain as a process}
One can choose the chain in a concrete way. Put $a=1$ if $N$ is even and $a=2$ if $N$ is odd. An \emph{$a$-factor} of a graph is a spanning $a$-regular subgraph. The \emph{successive process} starts from a regular graph $M_K$ of degree $K$; given $M_d$, one obtains $M_{d+a}$ by adding to $M_d$ a uniformly random $a$-factor of its complement. So for even $N$ one adds random perfect matchings one after the other. If there is no $a$-factor to add, the process stops.

\begin{maintheorem}[the successive process]\label{thm:process}
\leavevmode
\begin{enumerate}
\item[(i)] Let $N$, $K$ and $\delta_{N,K}$ be as in Theorem~\ref{thm:rate}, and let $(M_d)$ be the successive process that starts from a graph $M_K$ with law $\mu_K$. There are random graphs $G_d$ with exactly the law $\mu_d$, defined on the same probability space, such that, with probability at least $1-\delta_{N,K}$, $G_d=M_d$ for all $d$ with $K\le d\le N-1-K$ and $Nd$ even.
\item[(ii)] For every $\eps>0$ there is $K_0$ such that, for every $K\ge K_0$, the same holds with probability at least $1-\eps$ for the successive process that starts from the \emph{empty} graph, if $NK$ is even and $N\ge N_0(K,\eps)$.
\end{enumerate}
\end{maintheorem}

Since $M_d\subset M_{d+a}$ by construction, (i) contains Theorem~\ref{thm:rate}. There is also a static description, in terms of a random partition of the edges of the complete graph $K_N$ into $a$-factors. For even $N$ these are the partitions into perfect matchings, which are called \emph{one-factorizations}. Such a partition is \emph{ordered} if its members are numbered.

\begin{maincorollary}\label{cor:schedule}
For every $\eps>0$ there is $K_0$ such that, for every $K\ge K_0$ and every $N\ge N_0(K,\eps)$ with $NK$ even, there are a uniform ordered partition $(F_1,\dots,F_{(N-1)/a})$ of $K_N$ into $a$-factors and random graphs $G_d$ with exactly the law $\mu_d$, defined on one probability space, such that, with probability at least $1-\eps$,
\[
 G_d=F_1\cup\dots\cup F_{d/a}\qquad\text{for all }d\text{ with }K\le d\le N-1-K\text{ and }Nd\text{ even}.
\]
\end{maincorollary}

Theorem~\ref{thm:process}(ii) and Corollary~\ref{cor:schedule} use more results of earlier articles than the other statements; see Subsection~\ref{ss:rests}.

\subsection{Regular graphs ordered by inclusion}
By the theorem of Sperner \cite{Sperner}, the largest families of subsets of a finite set in which no member contains another one are families of all subsets of a given size. This applies to the set of all graphs on $[N]$, ordered by inclusion, because a graph is a subset of the set of pairs of vertices. The chain gives an analogue for regular graphs. Let $\Reg_d$ be the set of the $d$-regular graphs on $[N]$, and let $\Deg_N$ be the set of the degrees of the chain of Theorem~\ref{thm:chain}: all degrees from $2$ to $N-3$ if $N$ is even, and all even degrees from $2$ to $N-1$ if $N$ is odd. An \emph{antichain} is a family of graphs in which no graph contains another one.

The next theorem is the analogue of an inequality for subsets that is due to Lubell \cite{Lubell}, Yamamoto \cite{Yamamoto} and Meshalkin \cite{Meshalkin} and is known by their initials. (We have not consulted the texts of these three articles, nor those of \cite{Sperner} and \cite{Dilworth}.)

\begin{maintheorem}[LYM inequality]\label{thm:lym}
For every $\eps>0$ there is $N_0$ such that the following holds for every $N\ge N_0$.
\begin{enumerate}
\item[(i)] Let $k\ge1$ and let $\cA$ be a family of regular graphs on $[N]$ with degrees in $\Deg_N$. If $\cA$ does not contain $k+1$ graphs $H_0\subsetneq H_1\subsetneq\dots\subsetneq H_k$, then
\[
 \sum_{d\in\Deg_N}\frac{|\cA\cap\Reg_d|}{|\Reg_d|}\le k\,(1+\eps).
\]
In particular the sum is at most $1+\eps$ if $\cA$ is an antichain. The number $N_0$ does not depend on $k$.
\item[(ii)] Let $N$ be even. If the degrees $1$ and $N-2$ are admitted as well, the best constant for antichains is $2$: every antichain $\cA$ of regular graphs on $[N]$ with degrees from $1$ to $N-2$ satisfies
\[
 \sum_{d=1}^{N-2}\frac{|\cA\cap\Reg_d|}{|\Reg_d|}\le2+\eps,
\]
and there is one for which the sum is at least $2-\eps$.
\end{enumerate}
\end{maintheorem}

In (i) the constant $k$ is best possible if $k\le|\Deg_N|$, as one sees by taking the union of $k$ of the sets $\Reg_d$, $d\in\Deg_N$. (For larger $k$ the sum is at most $|\Deg_N|$.) The two degrees that are critical in (ii) contain few graphs, and they do not matter for the size of an antichain.

\begin{maincorollary}[Sperner theorem]\label{cor:sperner}
For every $\eps>0$ there is $N_0$ such that, for every $N\ge N_0$, an antichain of regular graphs on $[N]$, of any degrees from $0$ to $N-1$, has at most $(1+\eps)\max_d|\Reg_d|$ elements.
\end{maincorollary}

Since each set $\Reg_d$ is an antichain, this is the size of the largest antichain up to a factor $1+o(1)$.

A set $\cQ$ of graphs on $[N]$ is called \emph{increasing} if it is stable under the addition of edges. By Theorem~\ref{thm:pair}, $\mu_d(\cQ)$ is then almost increasing in $d$: it is at most $\mu_{d'}(\cQ)+o(1)$ for $d<d'$ in $\Deg_N$. The chain gives more: all the decreases together are small.

\begin{maincorollary}\label{cor:drops}
For every $\eps>0$ there is $N_0$ such that, for every $N\ge N_0$ and every increasing set $\cQ$ of graphs on $[N]$,
\[
 \sum_{d}\bigl(\mu_d(\cQ)-\mu_{d^+}(\cQ)\bigr)^+\le\eps ,
\]
where $d$ runs over the elements of $\Deg_N$ other than the last one, and $d^+$ is the next element of $\Deg_N$.
\end{maincorollary}

\subsection{The two excluded steps}\label{ss:excluded}
The steps from $1$ to $2$ and from $N-3$ to $N-2$ have to be excluded, for even $N$. A $1$-regular graph is a perfect matching, and a $2$-regular graph, which is a disjoint union of cycles, contains a perfect matching only if all its cycles are even. For a random $2$-regular graph this has probability $o(1)$, because the expected number of odd cycles of length at most $K$ has a limit that tends to infinity with $K$ (Proposition~\ref{prop:excluded}). So $\PP(G_1\subset G_2)\to0$ for \emph{every} coupling of $\mu_1$ and $\mu_2$. Taking complements, which reverses inclusions, one gets the same for $(N-3,N-2)$.

So in Theorem~\ref{thm:chain} the graph $G_1$ cannot be placed before $G_2$, nor $G_{N-2}$ after $G_{N-3}$. The obstacle concerns these two steps only, not the degrees $1$ and $N-2$ as such. One can attach the two graphs on the side: there are random graphs $G_1,\dots,G_{N-2}$ with exactly the laws $\mu_1,\dots,\mu_{N-2}$ such that, with probability $1-o(1)$, the chain of Theorem~\ref{thm:chain} is nested, $G_1\subset G_3$ and $G_{N-4}\subset G_{N-2}$ (Proposition~\ref{prop:side}).

When $N$ is odd all degrees are even, and there is no exception.

\subsection{What was known, and what is new}\label{ss:known}
\emph{More than two degrees.} For even $N$, $d\to\infty$ with $d=O(N^{1/7}/\log N)$ and $\eta_N=o(1)$, Gao \cite[Theorem~7]{Gao} coupled all the degrees of the interval $[d,(1+\eta_N)d]$ at once. He glues couplings of consecutive degrees along their common marginal, which is also what we do. In his proof the error of the step from $d$ to $d+1$ is $O(1/d)$, and the sum of these errors over all degrees diverges. For even $N$ and $3\le d\le N^{1/10}$, Hollom, Lichev, Mond, Portier and Wang \cite[Corollary~3.2]{HLMPW} proved an estimate with an error $O(d^{-1.1})$, whose sum converges, and they use the sum to couple two degrees. For $d_2\le N^{1/10}$ the two articles together give in a few lines a chain $G_{K}\subset G_{K+1}\subset\dots\subset G_{d_2}$ that fails with probability $O(K^{-1/10})+o(1)$; we have not found this stated. Behague, Il'kovi\v c and Montgomery \cite[after Conjecture~1.2]{BIM} remark that the case of even $N$ and $d_2=d_1+1$ is perhaps the most interesting one, because good bounds on the probabilities may imply more; this is what happens here. In the range $b\le d\le N-1-b$, a coupling of a successive random choice of factors with uniform regular graphs of all the degrees met on the way is contained in the proof of \BD{Proposition~3.6}, a preprint of the author; it is attributed there to an idea of Mira \cite[Appendix~B]{Mira} on Latin squares.

What seems to be new is the chain over the whole range of degrees, including the bounded ones; the case of odd $N$; the comparison with the successive process and with a random factorization of $K_N$ for all degrees at once; and the consequences for regular graphs ordered by inclusion. We have found no text in which the existence of the whole chain is proved or conjectured.

\emph{Order.} Smith and Tomon \cite{ST} proved that, for $n$ large, the connected graphs on $[n]$, ordered by inclusion, have the Sperner property: the largest antichain is a set of graphs with a given number of edges. This answered a question of Katona. They ask for which graph properties that are stable under the addition of edges the same is true. Regularity is not such a property, and our result is asymptotic only. We found no earlier work on antichains of regular graphs.

\emph{Two degrees.} Table~\ref{tab:known} lists the pairs of degrees for which, to our knowledge, the conjecture had been proved, as $N\to\infty$. For each pair $(d_1,d_2)$ one can add the pair $(N-1-d_2,N-1-d_1)$, by complementation. The trivial pairs, with $d_1=0$, $d_1=d_2$ or $d_2=N-1$, are omitted, and $d_1<d_2$ throughout. We have read the statements in the arXiv versions of these articles, and not checked the proofs.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}l l l@{}}
\toprule
degrees, with $k=d_2-d_1$ & $N$ & source\\
\midrule
\multicolumn{3}{@{}l}{\emph{Stated in the source}}\\
$d_1=1$, $\ 3\le d_2\le N-1$ & even & \cite[Remark~1.3]{GIM}\\
$k=\Theta(N)$ & any & \cite[Corollary~1.7]{GIM}\\
$d_1=O(\log N)$, $\ d_2\gg\log^3N/\log\log N$ & any & \cite[Corollary~1.7]{GIM}\\
$\log N\ll d_1\ll N$, $\ d_2\gg d_1\frac{\log N}{\log d_1}\log\frac N{d_1}$ & any & \cite[Corollary~1.7]{GIM}\\
$d_1\gg\log^7N$, $\ d_1=O(N^{1/7}/\log N)$ & even & \cite[Theorem~6]{Gao}\\
$k=1$, $\ d_1\to\infty$, $\ d_1=o(N^{1/3})$ & even & \cite[Theorem~8]{Gao}\\
$3\le d_1\le N^{1/7}/\log N$, $\ d_2\to\infty$ & even & \cite[Theorem~1.2]{HLMPW}\\
$d_1\gg\log N$, $\ k=\Omega(d_1)$ & any & \cite[Introduction]{BIM}\\
$\min\{d_1,k\}\gg N/\log N$ & any & \cite[Corollary~1.9]{IMSZ}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Deduced here from the source}}\\
$k^2\bigl(N/\min\{d_1,N-d_1\}\bigr)^{2k}\le\frac13\log N$ & any & \cite[Theorem~1.3(iii)]{IMSZ}\\
$d_1^2\bigl(N/\min\{k,N-k\}\bigr)^{2d_1}\le\frac13\log N$ & any & \cite[Theorem~1.3(iii)]{IMSZ}\\
$d_2\le N^{1/10}$, $\ d_2\to\infty$ & even & \cite[Theorem~1.3]{Por}, with \cite{HLMPW}\\
$d_1=2$, $\ d_2\to\infty$ & even & \cite[Theorem~1.3]{Por} and \cite[Theorem~1.2]{HLMPW}\\
\bottomrule
\end{tabular}
\medskip
\caption{Earlier cases of Theorem~\ref{thm:pair}. Corollary~1.7 of \cite{GIM} is quoted from arXiv version~5. The result of \cite{BIM} is stated there as a consequence of their sandwich theorem.}\label{tab:known}
\end{table}

The last four lines are not stated in this form in the sources. They are obtained as follows. Isaev, McKay, Southwell and Zhukovskii \cite[Theorem~1.3]{IMSZ}, in the ranges in question, couple a uniform pair of disjoint regular graphs, together with their union, with three uniform regular graphs, so that all three equalities hold with probability $1-o(1)$. So each of the two degrees is nested in their sum. For example, $(d,d+1)$ is obtained for even $N$ when $\min\{d,N-d\}\ge N\sqrt{3/\log N}$, and $(d,d+2)$ for all $N$ when $\min\{d,N-d\}\ge N(12/\log N)^{1/4}$. Portier \cite[Theorem~1.3]{Por} proved that the union of a uniform pair of disjoint regular graphs is close to a uniform regular graph in total variation, when its degree is at most $N^{1/10}$ and tends to infinity. In this range each of the two graphs is itself almost uniform, by the proof of \cite[Corollary~2.9]{HLMPW}, and this gives the third of the four lines. The last one follows from it by transitivity (Lemma~\ref{lem:nest}(ii)), with \cite[Theorem~1.2]{HLMPW}.

\emph{What is new for two degrees.} For even $N$ the table covers every fixed $d_1$ when $d_2\to\infty$. We found no earlier proof in the following cases and their complements:
\begin{itemize}
\item $2\le d_1<d_2$ and $d_2$ is bounded;
\item $N$ is odd, $2\le d_1<d_2$, $d_1=O(\log N)$ and $d_2=O(\log^3N/\log\log N)$;
\item $N$ is even, $d_2=d_1+1$ and $\min\{d_1,N-1-d_1\}$ lies roughly between $N^{1/3}$ and $N/\sqrt{\log N}$.
\end{itemize}
Other pairs of close degrees are also missing from the table. The third family, however, is not new in substance. For even $N$ with $d_1\to\infty$ and $N-1-d_2\to\infty$, which includes the third family, the theorem follows at once from \OF{Corollary~C}, an earlier preprint of the author, as explained in Subsection~\ref{ss:idea1}; this consequence was not stated there. For odd $N$, the pairs of the second family with $d_2\to\infty$ also follow from \RU{Theorem~2(ii)}, which appeared at the same time as version~1 of the present article. So for odd $N$ the case that is proved only here is that of bounded $d_2$, with its complement. In the ranges of the table Theorem~\ref{thm:pair} gives nothing new.

\emph{Bounded degrees.} For fixed $d_2\ge3$, even $N$ and $1\le d_1<d_2$, it is a classical fact that the law $\mu_{d_2}$ is contiguous to the law of the union of a random $d_1$-regular and a random $(d_2-d_1)$-regular graph conditioned to be disjoint. This is a case of \cite[Theorem~2.2]{HLMPW}, where it is quoted from the survey of Wormald \cite{Wor}; see also \cite{Janson,MRRW}. (We have not consulted the texts of these last three works.) But, as Gao \cite{Gao} points out, contiguity does not provide a coupling.

\emph{A conjecture that we do not treat.} Behague, Il'kovi\v c and Montgomery propose a conjecture of a different kind \cite[Conjecture~1.3]{BIM}, which for a given $d$ places a random $d$-regular graph inside the random graph process $\Gamma_0\subset\Gamma_1\subset\cdots$, in which the edges of $K_N$ are added one by one in random order. It asks for a single graph $G$ with law $\mu_d$, defined together with the process, such that with probability $1-o(1)$ the following holds for all $i$: if $\Gamma_i$ has maximum degree at most $d$, then $\Gamma_i\subset G$, and if $\Gamma_i$ has minimum degree at least $d$, then $G\subset\Gamma_i$. It concerns one degree $d$ at a time and another process. Our theorems do not prove it, nor any case of it, and we see no implication between it and Theorem~\ref{thm:chain}, in either direction.

\subsection{First idea: cut the complete graph into matchings}\label{ss:idea1}
Let $N$ be even. An \emph{ordered one-factorization} of the complete graph $K_N$ is a sequence $(M_1,\dots,M_{N-1})$ of pairwise disjoint perfect matchings with union $K_N$. Choose one uniformly at random and put
\[
 H_s=M_1\cup\dots\cup M_s\qquad(0\le s\le N-1).
\]
Then $H_s$ is $s$-regular, and $H_0\subset H_1\subset\dots\subset H_{N-1}$. So the nesting is for free, and the question becomes whether $H_s$ is close to a uniform $s$-regular graph. The probability that $H_s=G$ is proportional to
\[
 \Col(G)\cdot\Col(\cG),
\]
where $\Col$ is the number of ordered one-factorizations of a regular graph, and $\cG$ is the complement of $G$. So $H_s$ is almost uniform if this product is almost the same for almost all $s$-regular graphs. This is the case when $s$ and $N-1-s$ are both large. Indeed the number $\Col(G)$, divided by its mean, is close to $1$ in $L^1$ for a random regular graph of large degree, by a theorem of \cite{RU}; and the normalising constant is controlled by the asymptotic number of regular graphs. This proves Theorem~\ref{thm:pair} for even $N$ when $d_1$ and $N-1-d_2$ are larger than a constant that depends on $\eps$ (Section~\ref{sec:unbounded}).

The idea that successive unions of matchings are nested is not new. Hollom, Lichev, Mond, Portier and Wang \cite{HLMPW} use unions of successive disjoint random perfect matchings for the same purpose, in the range shown in Table~\ref{tab:known}. What differs is the random object, a one-factorization of the whole graph $K_N$, which treats sparse and dense graphs in the same way. That $H_s$ is close to uniform is \OF{Corollary~C}; the proof given here is shorter, because it can use \cite{RU}.

\subsection{Second idea: remove a well-chosen matching}\label{ss:idea2}
For bounded degrees the first idea is not available, because the number $\Col(G)$ then depends noticeably on the short cycles of $G$. By transitivity, for $N$ even it suffices to pass from degree $s$ to degree $s-1$ for each fixed $s\ge3$. Let $G$ have law $\mu_s$. We want to remove a random perfect matching $M$ of $G$ in such a way that $G\setminus M$ is almost uniform.

A uniform perfect matching of $G$ is not a good choice. To see why, consider the uniform law on the pairs $(G,M)$, where $M$ is a perfect matching of the $s$-regular graph $G$. Under this law $G\setminus M$ is almost uniform (this can be deduced from Lemma~\ref{lem:added} below), but $G$ is not: its law is biased by the number of perfect matchings of $G$. It is known from the method of small subgraph conditioning (see \cite{Janson,Wor}) that this number is governed by the short cycles. Roughly speaking, every $k$-cycle of $G$ multiplies it by $1+(-1)^k(s-1)^{-k}$.

We compensate for this factor by a weight. Give to each pair $(G,M)$ the weight
\[
 \prod_{k=3}^{K}r_k^{\,\#\{k\text{-cycles of }G\text{ with at least one edge in }M\}},
 \qquad r_k=\frac{(s-1)^k-(s-2)^k}{(s-1)^k+(-1)^k-(s-2)^k} .
\]
The numbers $r_k$ have been chosen so that every $k$-cycle of $G$ contributes on average the factor $1$ to the sum of the weights over $M$. As a consequence this sum is almost the same for almost all $G$; we prove this by a second moment computation, in which two matchings $M,M'$ of the same graph appear. On the other hand, the weight does not spoil the law of $F=G\setminus M$. Given $F$, the cycles that meet $M$ are created by adding $M$ to $F$, and their numbers have asymptotically the same law for almost all $F$. So, if $G$ has law $\mu_s$ and $M$ is chosen in $G$ with a probability proportional to its weight, the graph $G\setminus M$ has almost the law $\mu_{s-1}$.

For $s=2$ and odd $k$ the denominator of $r_k$ is zero. This is the exception $(1,2)$: an odd cycle has no perfect matching, and no weight can repair this.

\subsection{Odd \texorpdfstring{$N$}{N}}
If $N$ is odd there are no perfect matchings. We take the nested graphs $F'\subset G'$ constructed on $N+1$ vertices, delete one vertex $v$, and restore the degrees of its neighbours by adding a random perfect matching on them, first on the neighbours in $F'$ and then on the other neighbours in $G'$. This works for degrees $o(\sqrt N)$, provided that the neighbours of $v$ in $F'$ are almost a uniform subset of its neighbours in $G'$. For large degrees we use, as in the first idea, the cycles of a random Hamiltonian decomposition of $K_N$.

\subsection{Third idea: errors with a convergent sum}\label{ss:idea3}
Consider a step from $d$ to $d+a$, where $a=1$ for even $N$ and $a=2$ for odd $N$, and choose uniformly a pair $(F,H)$ of nested regular graphs of degrees $d$ and $d+a$. Neither of the two graphs is uniform. The law of $H$ is biased by the number $Z_a(H)$ of its $a$-factors, and the law of $F$ by the number $Z_a(F^{\mathsf c})$ of $a$-factors of its complement. Let
\[
 \bias_j=\tfrac12\,\E_j\Bigl|\frac{Z_a}{\E_jZ_a}-1\Bigr| ,
\]
where $\E_j$ is the expectation under $\mu_j$. Then the two laws are at distance exactly $\bias_{d+a}$ and $\bias_{N-1-d}$ from uniform. So $(d,d+a)$ can be coupled with a probability of failure at most $\bias_{d+a}+\bias_{N-1-d}$. Consecutive couplings are then glued along their common marginal, which is \emph{exactly} uniform, so that the errors do not spoil the following steps. The chain from $K$ to $N-1-K$ fails with probability at most $2\sum_{j>K}\bias_j$, and it remains to see that this series converges.

For $j\ge b$ this is a theorem of \cite{BD}, where $\bias_j=O(j^{-1-\omega})$ is proved for the same purpose: to follow a successive choice of factors through all degrees. For small $j$ we go through the second moment computation of \cite{BD} once more, now keeping the error terms. The relative variance of $Z_a$ is $O(j^{-3})+O(N^{-2/25})$, so that $\bias_j=O(j^{-3/2}+N^{-1/25})$. It does not matter whether $a=1$ or $a=2$, nor whether $N$ is even or odd.

Near the ends of the interval of degrees the errors $\bias_j$ do not tend to $0$ as $N\to\infty$, and the uniform pair is not good enough. But for fixed $K$ there are only finitely many steps there, and for each of them we use the weights of the second idea. One lets first $N\to\infty$ and then $K\to\infty$; this is why Theorem~\ref{thm:chain} gives no speed.

\subsection{Fourth idea: one chain sees all degrees}
The inequality of Theorem~\ref{thm:lym} follows from the chain by the classical argument of Lubell \cite{Lubell} for subsets. Since every $G_d$ is exactly uniform, the left side of the inequality in (i) is the expected number of degrees $d$ with $G_d\in\cA$. If the chain is nested, there are at most $k$ such degrees. If $J$ inclusions fail, the chain falls into $J+1$ nested pieces, and there are at most $k(J+1)$. So it is the \emph{expected number} of failures that must tend to $0$, and this is what the sum of the errors controls.

\subsection{What the proof rests on}\label{ss:rests}
The part on bounded degrees (Sections~\ref{sec:bounded} and~\ref{sec:odd} up to Proposition~\ref{prop:oddbounded}) is self-contained. For the other degrees we use results of earlier articles by the author. They are preprints that have not been refereed.
\begin{itemize}
\item Theorem~\ref{thm:pair} uses three statements from \cite{BD} and \cite{RU}, quoted in Section~\ref{sec:unbounded}; \cite{RU} rests on \cite{BD,DH,HDa,OF}. The three statements have been verified in Lean.
\item Theorems~\ref{thm:chain}, \ref{thm:rate}, \ref{thm:process}(i) and~\ref{thm:lym}(i), with Corollaries~\ref{cor:sperner} and~\ref{cor:drops}, use only \cite{BD}, besides the self-contained part: the local estimate \BD{Theorem~3.2} and the second moment computation of \BD{Sections~4 and~5}. Theorem~\ref{thm:lym}(ii) uses Theorem~\ref{thm:pair} as well.
\item Theorem~\ref{thm:process}(ii) uses in addition \RU{Theorems~6(ii) and~7}, and Corollary~\ref{cor:schedule} uses \RU{Theorem~6(i)} as well. These two theorems have been verified in Lean.
\end{itemize}
Theorems~\ref{thm:chain}, \ref{thm:rate} (with the bound $2CK^{-\omega}$), \ref{thm:pair} and~\ref{thm:lym} and Corollaries~\ref{cor:sperner} and~\ref{cor:drops} have been verified in Lean. Theorem~\ref{thm:process} and Corollary~\ref{cor:schedule} have not. Section~\ref{sec:formal} gives the details.

\subsection{Organisation}
Section~\ref{sec:tools} contains general facts on couplings and a lemma on convergence to Poisson laws. Sections~\ref{sec:unbounded} to~\ref{sec:assembly} prove Theorem~\ref{thm:pair}: Section~\ref{sec:unbounded} treats large degrees, Section~\ref{sec:bounded} bounded degrees for $N$ even, Section~\ref{sec:odd} the sparse case for $N$ odd, and the pieces are assembled in Section~\ref{sec:assembly}. Section~\ref{sec:chain} proves Theorems~\ref{thm:chain} and~\ref{thm:rate}. Of the preceding sections it uses only Section~\ref{sec:tools} and Propositions~\ref{prop:evenbounded}, \ref{prop:oddbounded} and~\ref{prop:excluded}. Section~\ref{sec:process} treats the successive process, and Section~\ref{sec:order} the order by inclusion. Section~\ref{sec:remarks} contains remarks and questions.

\section{Tools}\label{sec:tools}

\subsection{Notation}
All graphs are simple unless they are called multigraphs, and have a labelled vertex set, usually $[N]$. An inclusion $G_1\subset G_2$ is an inclusion of edge sets. We write $\Reg_s=\Reg_{N,s}$ for the set of $s$-regular graphs on $[N]$, $\mu_s=\mu_{N,s}$ for the uniform law on it, and $\E_s$ for the expectation under $\mu_s$. The complement of $G$ is $\cG$. If $F\subset G$, then $G\setminus F$ is $G$ with the edges of $F$ removed. The set of neighbours of $v$ in $G$ is $N_G(v)$. We write $x^+=\max(x,0)$ and $(2a-1)\df=1\cdot3\cdots(2a-1)$, which is the number of perfect matchings of $2a$ points.

The total variation distance of two laws on a finite set is $\TV(\alpha,\beta)=\frac12\sum_x|\alpha(x)-\beta(x)|$. If $\alpha$ has the density $p$ with respect to $\beta$, then $\TV(\alpha,\beta)=\frac12\E_\beta|p-1|=\E_\beta(1-p)^+$. Applying the same map, or the same random kernel, to two laws does not increase their distance. Conditioning a law on an event of probability at least $1-\eta$ changes it by at most $\eta$. We say that a random variable is within $\eta$ of a law if the distance between its law and this law is at most $\eta$.

\subsection{Couplings}
\begin{lemma}[gluing]\label{lem:glue}
Let $(X_1,X_2)$ be a pair of random variables with finitely many values, and suppose that $X_i$ is within $\eta_i$ of a law $\alpha_i$ for $i=1,2$. Then there are random variables $Y_1,Y_2$, defined together with $(X_1,X_2)$ on a suitable probability space, such that $Y_i$ has law $\alpha_i$ and $\PP(Y_i\ne X_i)\le\eta_i$.
\end{lemma}
\begin{proof}
For each $i$ there is a pair $(X_i',Y_i')$ in which $X_i'$ has the law of $X_i$, $Y_i'$ has law $\alpha_i$ and $\PP(X_i'\ne Y_i')=\TV\le\eta_i$. Given $(X_1,X_2)=(x_1,x_2)$, choose $Y_1$ and $Y_2$ independently, $Y_i$ with the conditional law of $Y_i'$ given $X_i'=x_i$.
\end{proof}

For $0\le\eps\le1$ we say that the pair $(d_1,d_2)$ is \emph{$\eps$-nested} (on $N$ vertices) if $\mu_{d_1}$ and $\mu_{d_2}$ are the laws of two random graphs $G_1,G_2$ on a common probability space with $\PP(G_1\subset G_2)\ge1-\eps$. Whenever this is said, $Nd_1$ and $Nd_2$ are even and $0\le d_1\le d_2\le N-1$.

\begin{lemma}\label{lem:nest}
Let $N\ge1$.
\begin{enumerate}
\item[(i)] If $F\subset G$ are random graphs within $\eta_1$ of $\mu_{d_1}$ and within $\eta_2$ of $\mu_{d_2}$ respectively, then $(d_1,d_2)$ is $(\eta_1+\eta_2)$-nested.
\item[(ii)] \emph{(Transitivity.)} If $(d_1,d_2)$ is $\eps$-nested and $(d_2,d_3)$ is $\eps'$-nested, then $(d_1,d_3)$ is $(\eps+\eps')$-nested.
\item[(iii)] \emph{(Complements.)} If $(d_1,d_2)$ is $\eps$-nested, then so is $(N-1-d_2,N-1-d_1)$.
\item[(iv)] The pairs with $d_1=0$, $d_1=d_2$ or $d_2=N-1$ are $0$-nested.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{lem:glue}. For (ii), let $(G_1,G_2)$ and $(G_2',G_3)$ be the two couplings. Choose $G$ with law $\mu_{d_2}$ and then, independently given $G$, a graph with the conditional law of $G_1$ given $G_2=G$ and a graph with the conditional law of $G_3$ given $G_2'=G$. The two inclusions fail with probability at most $\eps$ and $\eps'$. For (iii), $G\mapsto\cG$ is a bijection from $\Reg_d$ to $\Reg_{N-1-d}$ that reverses inclusions; the parity condition is preserved because $N(N-1)$ is even. In (iv) the inclusion holds for every pair of graphs of these degrees, or for $G_1=G_2$.
\end{proof}

\subsection{Convergence to Poisson laws}
Write $(x)_r=x(x-1)\cdots(x-r+1)$. The following is the usual method of factorial moments. We include the short proof.

\begin{lemma}\label{lem:poisson}
Let $X^{(n)}=(X^{(n)}_1,\dots,X^{(n)}_m)$ be random vectors of nonnegative integers and $\lambda_1,\dots,\lambda_m\ge0$. Suppose that, for all integers $r_1,\dots,r_m\ge0$,
\begin{equation}\label{eq:factorial}
 \E\prod_{i=1}^m(X^{(n)}_i)_{r_i}\longrightarrow\prod_{i=1}^m\lambda_i^{r_i}\qquad(n\to\infty).
\end{equation}
Then the law of $X^{(n)}$ converges in total variation to the law of a vector $P=(P_1,\dots,P_m)$ of independent Poisson variables with means $\lambda_1,\dots,\lambda_m$. In particular $\E f(X^{(n)})\to\E f(P)$ for every bounded function $f$, uniformly over the functions with $|f|\le1$.
\end{lemma}
\begin{proof}
All moments of $X^{(n)}$ are bounded, so the laws are tight. Let $X$ be the limit in law along a subsequence. By uniform integrability, $\E\prod_i(X_i)_{r_i}=\prod_i\lambda_i^{r_i}$. For $t_1,\dots,t_m\ge0$ we have $(1+t)^x=\sum_r(x)_rt^r/r!$, and by monotone convergence
\[
 \E\prod_i(1+t_i)^{X_i}=\sum_{r_1,\dots,r_m}\prod_i\frac{\lambda_i^{r_i}t_i^{r_i}}{r_i!}=\prod_i\e^{\lambda_it_i}<\infty .
\]
So the power series $\E\prod_iz_i^{X_i}$ converges for all complex $z_i$, and it agrees with $\prod_i\e^{\lambda_i(z_i-1)}$ when all $z_i\ge1$, hence everywhere. Thus $X$ has the law of $P$. As every subsequence has a further subsequence with this limit, $X^{(n)}\to P$ in law. On the countable discrete set $\mathbb Z_{\ge0}^m$ this means convergence of the probability of each point, and for probability laws it implies convergence in total variation (Scheff\'e).
\end{proof}

\section{Large degrees}\label{sec:unbounded}

\subsection{Three statements from earlier articles}
Put
\[
 c=\sqrt2\,\e^{1/4},\qquad W(s)=\Bigl(\frac{s!}{s^{s/2}}\Bigr)^N,\qquad M_s=c^{\,s-1}\,W(s)\,\e^{-s/(6N)} .
\]
For $N$ even and a regular graph $G$ of degree $s\ge1$ on $[N]$, let $\Col(G)$ be the number of ordered one-factorizations of $G$, that is, of $s$-tuples of pairwise disjoint perfect matchings with union $G$.

\begin{proposition}[{\RU{Theorem~3}}]\label{in:count}
\begin{enumerate}
\item[(i)] As $N\to\infty$ through the even integers, $\E_s\Col=(1+o(1))\,M_s$, uniformly for $1\le s\le N-1$.
\item[(ii)] For every $\eta>0$ there is $D_0$ such that $\E_s|\Col/M_s-1|\le\eta$ for every $s\ge D_0$ and every even $N>s$.
\end{enumerate}
\end{proposition}

\begin{proposition}[{\BD{Proposition~3.3}}]\label{in:regular}
As $N\to\infty$, uniformly for $1\le s\le N-2$ with $Ns$ even,
\[
 |\Reg_s|=(1+o(1))\,\frac{c\,W(N-1)}{W(s)\,W(N-1-s)} .
\]
\end{proposition}

For $N=2n+1$, an ordered Hamiltonian decomposition of $K_N$ is a sequence $(C_1,\dots,C_n)$ of pairwise disjoint Hamilton cycles with union $K_N$. Put
\[
 b=b(N)=\lfloor N^{1/200}\rfloor .
\]

\begin{proposition}[{\RU{Theorem~8(i)}}]\label{in:hamilton}
For every $\eta>0$ there is $n_0$ such that, for $n\ge n_0$, $N=2n+1$ and $b\le j\le n-b$, in a uniform ordered Hamiltonian decomposition of $K_N$ the graph $C_1\cup\dots\cup C_j$ is within $\eta$ of $\mu_{2j}$.
\end{proposition}

(In \cite{RU} the cycles are those with numbers in any fixed set of $j$ elements. The existence of ordered one-factorizations and Hamiltonian decompositions of complete graphs is classical.)

\subsection{The colours of a random one-factorization, \texorpdfstring{$N$}{N} even}

\begin{proposition}\label{prop:colours}
For every $\eps>0$ there is $D_0$ such that the following holds for every even $N$ and every $s$ with $D_0\le s\le N-1-D_0$. Let $(M_1,\dots,M_{N-1})$ be a uniform ordered one-factorization of $K_N$. Then $H_s=M_1\cup\dots\cup M_s$ is within $\eps$ of $\mu_s$.
\end{proposition}
\begin{proof}
Write $D=N-1$. Let $G\in\Reg_s$. An ordered one-factorization of $K_N$ with $H_s=G$ consists of an ordered one-factorization of $G$ and one of $\cG$. So there are exactly $\Col(G)\Col(\cG)$ of them. Put
\[
 X(G)=\frac{\Col(G)}{M_s},\qquad Y(G)=\frac{\Col(\cG)}{M_{D-s}} .
\]
Summing over $G$ we find that the density of the law of $H_s$ with respect to $\mu_s$ is
\[
 p=\frac{XY}\theta,\qquad\theta=\E_s[XY]=\frac{\Col(K_N)}{|\Reg_s|\,M_s\,M_{D-s}} .
\]

\emph{The value of $\theta$.} The only $D$-regular graph is $K_N$, so Proposition~\ref{in:count}(i) gives $\Col(K_N)=(1+o(1))M_D$. With Proposition~\ref{in:regular},
\[
 \theta=(1+o(1))\,\frac{M_D\,W(s)\,W(D-s)}{c\,W(D)\,M_s\,M_{D-s}}=1+o(1),\qquad\text{uniformly in }1\le s\le D-1 .
\]
Indeed the factors $W$ cancel, the exponent of $c$ is $(D-1)-1-(s-1)-(D-s-1)=0$, and the exponent of $\e$ is $(-D+s+(D-s))/(6N)=0$.

\emph{Conclusion.} Let $\eta=\eps/3$. If $G$ has law $\mu_s$, then $\cG$ has law $\mu_{D-s}$. So, if $s$ and $D-s$ are at least the constant of Proposition~\ref{in:count}(ii), then $\E_s|X-1|\le\eta$ and $\E_s|Y-1|\le\eta$. We also have $N>2D_0$, so, if $D_0$ is large enough, $|\theta-1|\le\eta$.

For $x,y\ge0$ one has $(1-xy)^+\le(1-x)^++(1-y)^+$: if $x\le1$, then $1-xy=(1-x)+x(1-y)\le(1-x)^++(1-y)^+$, and if $x>1$, then $1-xy\le(1-y)^+$. Therefore
\begin{align*}
 \TV(H_s,\mu_s)=\E_s(1-p)^+&\le\E_s(1-XY)^++\E_s\Bigl(XY-\frac{XY}\theta\Bigr)^+\\
 &\le\E_s(1-X)^++\E_s(1-Y)^++(\theta-1)^+\le3\eta=\eps .\qedhere
\end{align*}
\end{proof}

It is not enough to know that $X$ and $Y$ are close to $1$ with high probability: part of the mass of $H_s$ could still lie on a small set of graphs. This is excluded by $\theta\to1$.

\begin{corollary}\label{cor:evenlarge}
For every $\eps>0$ there is $D_0$ such that, for every even $N$, all pairs $(d_1,d_2)$ with $D_0\le d_1\le d_2\le N-1-D_0$ are $\eps$-nested.
\end{corollary}
\begin{proof}
Since $H_{d_1}\subset H_{d_2}$, this follows from Proposition~\ref{prop:colours}, with $\eps/2$ in place of $\eps$, and Lemma~\ref{lem:nest}(i).
\end{proof}

\begin{corollary}\label{cor:oddlarge}
For every $\eps>0$ there is $N_0$ such that, for every odd $N\ge N_0$, all pairs $(d_1,d_2)$ of even numbers with $2b\le d_1\le d_2\le N-1-2b$ are $\eps$-nested.
\end{corollary}
\begin{proof}
Take the graphs $C_1\cup\dots\cup C_{d_1/2}\subset C_1\cup\dots\cup C_{d_2/2}$ of Proposition~\ref{in:hamilton}. With $N=2n+1$, the condition $b\le j\le n-b$ means that $2b\le2j\le N-1-2b$. Conclude with Lemma~\ref{lem:nest}(i).
\end{proof}

\section{Bounded degrees, \texorpdfstring{$N$}{N} even}\label{sec:bounded}

In this section $N$ is even and tends to infinity, and $s\ge3$ is fixed. Implicit constants depend on $s$ and on the parameters $K$ and $R$ introduced below, unless stated otherwise. We prove the following.

\begin{proposition}\label{prop:evenbounded}
Let $1\le a<t$ be fixed integers with $(a,t)\ne(1,2)$. For every $\eps>0$ there is $N_0$ such that $(a,t)$ is $\eps$-nested for every even $N\ge N_0$.
\end{proposition}

\subsection{The weight}
For $k\ge3$ let
\begin{equation}\label{eq:rk}
 r_k=\frac{(s-1)^k-(s-2)^k}{(s-1)^k+(-1)^k-(s-2)^k} .
\end{equation}
Since $x^k-(x-1)^k\ge x^{k-1}\ge4$ for $x=s-1\ge2$, the denominator is at least $3$ and $r_k>0$. Let $K\ge3$ and $R\ge0$ be integers. For $G\in\Reg_s$ and a perfect matching $M$ of $G$, let $Y_k(G)$ be the number of $k$-cycles of $G$, let $Z_k(G,M)$ be the number of $k$-cycles of $G$ with at least one edge in $M$, and put
\[
 \omega(G,M)=\prod_{k=3}^Kr_k^{Z_k(G,M)},\qquad \Om(G)=\ind{Y_k(G)\le R\text{ for }3\le k\le K}\sum_{M\subset G}\omega(G,M),
\]
where $M$ runs over the perfect matchings of $G$. The truncation by $R$ is there because $r_k>1$ for odd $k$: when it is satisfied,
\begin{equation}\label{eq:C}
 0<\omega(G,M)\le C:=\prod_{k=3}^K\max(1,r_k)^R .
\end{equation}
The truncation depends only on $G$, not on $M$.

If $\Om(G)>0$, let $\kappa(G,\cdot)$ be the law on the perfect matchings of $G$ proportional to $\omega(G,\cdot)$. If $\E_s\Om>0$, put $w(G)=\Om(G)/\E_s\Om$, and let $\QQ$ be the law on the pairs $(G,M)$ that is proportional to $\omega(G,M)\,\ind{Y_k(G)\le R,\ 3\le k\le K}$. So under $\QQ$ the graph $G$ has density $w$ with respect to $\mu_s$, and given $G$ the matching $M$ has law $\kappa(G,\cdot)$.

\begin{proposition}\label{prop:weight}
For every $\eps>0$ there are $K$, $R$ and $N_0$ (depending on $s$ and $\eps$) such that for every even $N\ge N_0$:
\begin{enumerate}
\item[(a)] $\E_s\Om>0$ and $\E_s(w-1)^2\le\eps$;
\item[(b)] if $(G,M)$ has law $\QQ$, then $G\setminus M$ is within $\eps$ of $\mu_{s-1}$;
\item[(c)] for every vertex $v$,
\[
 \E_s\Bigl[\ind{w(G)\ge\tfrac12}\sum_{u\in N_G(v)}\Bigl|\kappa\bigl(G,\{M\ni uv\}\bigr)-\frac1s\Bigr|\Bigr]\le\eps .
\]
\end{enumerate}
\end{proposition}

Part (a) says that the total weight is almost constant, (b) that removing the weighted matching gives an almost uniform graph, and (c) that the edge of $M$ at a given vertex is almost uniform. Part (c) is used only for odd~$N$. We choose first $K$, then $R$, then $N_0$.

Subsections~\ref{ss:pairings}--\ref{ss:star} contain the proof of Proposition~\ref{prop:weight}, and Subsection~\ref{ss:chain} deduces Proposition~\ref{prop:evenbounded}.

\subsection{Short cycles in random pairings}\label{ss:pairings}
In the pairing model each vertex of $[N]$ carries $s$ points, and a uniformly random pairing $\pair$ of the $sN$ points is chosen. Identifying the points of each vertex gives an $s$-regular multigraph. Every simple graph in $\Reg_s$ comes from exactly $(s!)^N$ pairings, so, given the event $\simple$ that the multigraph is simple, it has law $\mu_s$. A $k$-cycle of the multigraph is a set of $k$ pairs which join $k$ distinct vertices cyclically; a $1$-cycle is a loop and a $2$-cycle is formed by two parallel edges. So $\simple$ is the event that there is no $1$-cycle and no $2$-cycle.

We shall need three variants in which the points have colours, and we treat them together. Let $T$ be a finite set of colours. Suppose that, for each $N$ in some infinite set, at most $s$ points with colours in $T$ are attached to each vertex of $[N]$, and that there are constants $\pi(e)>0$ and $n(e,e')\ge0$ such that, as $N\to\infty$,
\begin{itemize}
\item the number of points of colour $e$ is even and equal to $(\pi(e)+o(1))N$;
\item the number of ordered pairs of distinct points $(p,q)$ attached to the same vertex, $p$ of colour $e$ and $q$ of colour $e'$, is $(n(e,e')+o(1))N$.
\end{itemize}
The points of each colour are paired uniformly at random, independently for the different colours. The edges of the resulting multigraph inherit the colours. Let
\[
 \tau(e,e')=\frac{n(e,e')}{\pi(e')}\qquad(e,e'\in T),
\]
and for a word $x=(x_1,\dots,x_k)\in T^k$, read cyclically, let $\wt x=\prod_{j\in\mathbb Z/k}\tau(x_{j-1},x_j)$. Reading the colours along a $k$-cycle gives a word up to rotation and reflection. We call the set of words obtained in this way the \emph{class} of the coloured cycle; it is an orbit of the dihedral group of order $2k$ acting on the positions.

\begin{lemma}\label{lem:cycles}
Fix $K$. In this model the numbers of $k$-cycles of the different classes $\xi$, for $1\le k\le K$, converge jointly in law, as $N\to\infty$, to independent Poisson variables with means $\frac1{2k}\sum_{x\in\xi}\wt x$.
\end{lemma}
\begin{proof}
We verify \eqref{eq:factorial}. A \emph{rooted} $k$-cycle is a sequence of distinct vertices $v_1,\dots,v_k$ with an ordered pair $(p_j,q_j)$ of distinct points attached to each $v_j$, such that $q_j$ is paired with $p_{j+1}$ for every $j\in\mathbb Z/k$. Every $k$-cycle, $k\ge1$, comes from exactly $2k$ rooted $k$-cycles. The word $x$ of a rooted cycle is formed by the colours $x_j$ of the pairs $q_jp_{j+1}$. Then $p_j$ has colour $x_{j-1}$ and $q_j$ has colour $x_j$.

For a given word $x$ the number of sequences $(v_j,p_j,q_j)$ with these colours is $N^k\prod_jn(x_{j-1},x_j)+o(N^k)$, since the sequences with repeated vertices are only $O(N^{k-1})$. The probability that $k$ given pairs of points, with colours $x_1,\dots,x_k$, all belong to the pairing is $(1+o(1))\prod_j(\pi(x_j)N)^{-1}$. So the expected number of rooted cycles with word $x$ tends to $\wt x$, and the expected number of $k$-cycles of class $\xi$ tends to $\frac1{2k}\sum_{x\in\xi}\wt x$.

A joint factorial moment as in \eqref{eq:factorial} is the expected number of ordered lists of distinct cycles with prescribed lengths and classes. The same computation shows that the lists of pairwise vertex-disjoint cycles contribute the product of the means, up to $o(1)$. Consider the other lists, and let $U$ be the union of the cycles of such a list, a multigraph with $V$ vertices and $E$ edges. Every vertex of $U$ has degree at least $2$, so each component of $U$ has at least as many edges as vertices, with equality only if it is a cycle. A component that is a cycle contains no other cycle; but two distinct cycles of the list have a common vertex, hence lie in the same component. So $E>V$. There are $O(1)$ possible shapes for $U$, each can be placed in $O(N^V)$ ways, and $E$ given pairs are present with probability $O(N^{-E})$. These lists contribute $O(N^{V-E})=O(1/N)$.
\end{proof}

With a single colour and $s$ points at each vertex, where now $s\ge2$ is any fixed integer, $\pi=s$, $n=s(s-1)$ and $\tau=s-1$. So the number of $k$-cycles of $\pair$ has the limiting mean
\begin{equation}\label{eq:lambda}
 \lambda_k=\frac{(s-1)^k}{2k}\qquad(k\ge1),
\end{equation}
and $\PP(\simple)\to\e^{-\lambda_1-\lambda_2}>0$. Conditioning on $\simple$ we see that under $\mu_s$ the vector $(Y_3,\dots,Y_K)$ converges in law to independent Poisson variables with means $\lambda_3,\dots,\lambda_K$.

As a first application we justify the exceptions in Theorem~\ref{thm:pair}.

\begin{proposition}\label{prop:excluded}
As $N\to\infty$ through the even integers, the largest value of $\PP(G_1\subset G_2)$ over all pairs of random graphs with laws $\mu_1$ and $\mu_2$ tends to $0$. The same is true for $\mu_{N-3}$ and $\mu_{N-2}$.
\end{proposition}
\begin{proof}
If $G_1\subset G_2$, then the $2$-regular graph $G_2$ has a perfect matching, so it has no odd cycle. By the case $s=2$ above, the probability that $G_2$ has no odd cycle of length at most $K$ tends to $\exp(-\sum\frac1{2k})$, where the sum is over the odd $k$ with $3\le k\le K$. This is arbitrarily small for $K$ large. The second statement follows by taking complements.
\end{proof}

\subsection{One planted matching}\label{ss:one}
We return to a fixed $s\ge3$. A perfect matching $M$ of the pairing $\pair$ is a set of $N/2$ pairs of $\pair$ that covers each vertex exactly once. Let $Z$ be the number of perfect matchings of $\pair$. Let $\QQ_1$ be the uniform law on the set of all pairs $(\pair,M)$, and $\QQ_2$ the uniform law on the set of all triples $(\pair,M,M')$, where $M,M'$ are perfect matchings of $\pair$. Thus, for all functions $f$,
\begin{equation}\label{eq:planted}
 \E\sum_Mf(\pair,M)=\E Z\cdot\QQ_1[f],\qquad\E\sum_{M,M'}f(\pair,M,M')=\E Z^2\cdot\QQ_2[f],
\end{equation}
where we write $\QQ_i[f]$ for expectations.

Under $\QQ_1$, condition on the point used by $M$ at each vertex. Then $M$ is a uniform pairing of these $N$ points, the other $(s-1)N$ points are paired uniformly, and the two pairings are independent. Give the colour $\cm$ to the points and edges of $M$ and the colour $\cf$ to the others. Here $\pi(\cm)=1$, $\pi(\cf)=s-1$, $n(\cm,\cm)=0$, $n(\cm,\cf)=n(\cf,\cm)=s-1$ and $n(\cf,\cf)=(s-1)(s-2)$. So
\begin{equation}\label{eq:tau}
 \tau=\begin{pmatrix}\tau(\cm,\cm)&\tau(\cm,\cf)\\\tau(\cf,\cm)&\tau(\cf,\cf)\end{pmatrix}=\begin{pmatrix}0&1\\s-1&s-2\end{pmatrix},\qquad\text{with eigenvalues }s-1\text{ and }-1 .
\end{equation}
For this matrix, and with the notation
\[
 \delta_k=\Bigl(\frac{-1}{s-1}\Bigr)^k,
\]
we get
\begin{equation}\label{eq:trace}
 \sum_{x\in\{\cm,\cf\}^k}\wt x=\operatorname{tr}\tau^k=(s-1)^k+(-1)^k=2k\,\lambda_k(1+\delta_k),\qquad\wt{(\cf,\dots,\cf)}=(s-2)^k .
\end{equation}
For $k\ge3$ put $\rho(x)=1$ if $x=(\cf,\dots,\cf)$, and $\rho(x)=r_k$ for the other words $x$ of length $k$. By the choice \eqref{eq:rk} of $r_k$,
\begin{equation}\label{eq:balance}
 \sum_{x\in\{\cm,\cf\}^k}\wt x\,\rho(x)=(s-2)^k+r_k\bigl((s-1)^k+(-1)^k-(s-2)^k\bigr)=(s-1)^k=2k\,\lambda_k .
\end{equation}
This is the identity for which the weight was made. It says that the expected number of $k$-cycles under $\QQ_1$, where each cycle is counted with the factor $\rho$ of its word, tends to $\lambda_k$, the limiting mean in the pairing model without a planted matching.

\subsection{The overlap of two matchings}\label{ss:overlap}
For $0\le i\le N/2$ let $t_i$ be the expected number of ordered pairs $(M,M')$ of perfect matchings of $\pair$ with exactly $i$ common edges, so that $\E Z^2=\sum_it_i$ and $\QQ_2(|M\cap M'|=i)=t_i/\E Z^2$. Put
\[
 I=I_N=\Bigl\{i:\ \Bigl|2i-\frac Ns\Bigr|\le N^{3/5}\Bigr\} .
\]

\begin{lemma}\label{lem:overlap}
As $N\to\infty$,
\[
 \sum_{i\notin I}t_i=o\bigl((\E Z)^2\bigr)\qquad\text{and}\qquad\frac{\E Z^2}{(\E Z)^2}\longrightarrow\sqrt{\frac{s-1}{s-2}}=\exp\sum_{k\ge1}\lambda_k\delta_k^2 .
\]
\end{lemma}

The limit is known; Adler and Haber \cite{AH}, who treat $k$-factors, attribute the results on perfect matchings of random regular graphs of fixed degree to Bollob\'as and McKay and to Janson. We need the first statement as well, and we prove both.

\begin{proof}
\emph{Formulas.} Choosing the $2i$ vertices covered by $M\cap M'$, the points used by $M\cap M'$ and by $M$ and $M'$ at the other vertices, and the pairs, we get
\begin{equation}\label{eq:ti}
 t_i=\binom N{2i}s^{2i}(2i-1)\df\,\bigl(s(s-1)\bigr)^{N-2i}\bigl((N-2i-1)\df\bigr)^2\,\frac{((s-2)N+2i-1)\df}{(sN-1)\df},
\end{equation}
since $i+2(\frac N2-i)=N-i$ pairs are prescribed and $sN-2(N-i)$ points remain. Similarly
\begin{equation}\label{eq:EZ}
 \E Z=s^N\,(N-1)\df\,\frac{((s-1)N-1)\df}{(sN-1)\df} .
\end{equation}
From \eqref{eq:ti}, for $0\le i<N/2$,
\begin{equation}\label{eq:ratio}
 \frac{t_{i+1}}{t_i}=\Bigl(1+\frac1{N-2i-1}\Bigr)\,\frac{(s-2)N+2i+1}{(s-1)^2(2i+2)} .
\end{equation}
Let
\[
 g(x)=\frac{s-2+x}{(s-1)^2x}\qquad(0<x\le1).
\]
This function is strictly decreasing and convex, $g(1/s)=1$ and $g(1)=1/(s-1)\le\frac12$. Put $h=N^{-2/5}$. By convexity there is a constant $c_1=c_1(s)\in(0,1)$ such that, for $N$ large,
\begin{equation}\label{eq:g}
 g(x)\ge1+c_1h\quad\text{if }0<x\le\tfrac1s-\tfrac h4,\qquad g(x)\le1-c_1h\quad\text{if }\tfrac1s+\tfrac h4\le x\le1 .
\end{equation}

\emph{Zone 1: $i$ small.} The last fraction in \eqref{eq:ratio} is
\[
 g\Bigl(\frac{2i+2}N\Bigr)\cdot\frac{(s-2)N+2i+1}{(s-2)N+2i+2}\ge\Bigl(1-\frac1N\Bigr)g\Bigl(\frac{2i+2}N\Bigr).
\]
So if $2i+2\le\frac Ns-\frac{hN}4$, then $t_{i+1}/t_i\ge(1-\frac1N)(1+c_1h)\ge1+\frac{c_1h}2$ for $N$ large. Let $i'$ be the largest integer with $2i'\le\frac Ns-\frac{hN}4$. If $2i<\frac Ns-hN$, then $i'-i\ge\frac{hN}4$ for $N$ large, and
\[
 t_i\le\Bigl(1+\frac{c_1h}2\Bigr)^{-hN/4}t_{i'}\le\e^{-c_2N^{1/5}}\,t_{i'},
\]
with a constant $c_2=c_2(s)>0$, because $h^2N=N^{1/5}$.

\emph{Zone 2: $i$ large.} For $i\ge1$ the last fraction in \eqref{eq:ratio} is at most $g(2i/N)$, because $\frac{y+1}{z+2}\le\frac yz$ when $0<z\le2y$. Let $2i\ge\frac Ns+\frac{hN}4$. If $2i\le N-\sqrt N$, the first factor of \eqref{eq:ratio} is at most $1+2N^{-1/2}$, and since $N^{-1/2}=o(h)$ we get $t_{i+1}/t_i\le1-\frac{c_1h}2$ for $N$ large. If $N-\sqrt N<2i\le N-12$, then the first factor is at most $\frac{12}{11}$ and $g(2i/N)\le\frac12+o(1)$, so $t_{i+1}/t_i\le\frac35$ for $N$ large. Finally, if $N-10\le2i\le N-2$, the first factor is at most $2$ and $t_{i+1}/t_i\le2$; this concerns five values of $i$. Let $i''$ be the smallest integer with $2i''\ge\frac Ns+\frac{hN}4$. As in zone~1 we obtain, for all $i$ with $2i>\frac Ns+hN$,
\[
 t_i\le2^5\,\e^{-c_2N^{1/5}}\,t_{i''},
\]
after decreasing $c_2$ if necessary.

Since $i',i''\in I$, we have proved that
\begin{equation}\label{eq:outside}
 \sum_{i\notin I}t_i\le2^5N\,\e^{-c_2N^{1/5}}\sum_{i\in I}t_i .
\end{equation}

\emph{Zone 3: $i\in I$.} Let $x=2i/N$. This number is bounded away from $0$ and $1$. We use $(2a-1)\df=\sqrt2\,(2a/\e)^a(1+O(1/a))$ and Stirling's formula in \eqref{eq:ti} and \eqref{eq:EZ}. The powers of $N/\e$ cancel, and
\begin{equation}\label{eq:stirling}
 \frac{t_i}{(\E Z)^2}=\bigl(1+O(\tfrac1N)\bigr)\,\frac{\sqrt2}{\sqrt{2\pi Nx(1-x)}}\;\e^{N\varphi(x)},
\end{equation}
where
\[
 \varphi(x)=-\frac x2\log x+\frac{s-2+x}2\log(s-2+x)+\Bigl(\frac s2-1\Bigr)\log s-(s-2+x)\log(s-1) .
\]
At $x=\frac1s$ we have $s-2+x=\frac{(s-1)^2}s$, and the terms with $\log(s-1)$ cancel. The coefficient of $\log s$ is $\frac1{2s}-\frac{(s-1)^2}{2s}+\frac s2-1=0$. So $\varphi(\frac1s)=0$. Moreover
\[
 \varphi'(x)=\tfrac12\log g(x),\qquad\varphi''(x)=\frac12\Bigl(\frac1{s-2+x}-\frac1x\Bigr),
\]
so $\varphi'(\frac1s)=0$ and $\varphi''(\frac1s)=-A$ with $A=\frac{s^2(s-2)}{2(s-1)^2}$.
For $i\in I$ we have $|x-\frac1s|\le N^{-2/5}$, so $N\varphi(x)=-\frac{NA}2(x-\frac1s)^2+O(N^{-1/5})$. For the same reason the factor $x(1-x)$ in \eqref{eq:stirling} can be replaced by its value $\frac{s-1}{s^2}$ at $x=\frac1s$, at the cost of a factor $1+O(N^{-2/5})$. The numbers $x=2i/N$ have spacing $2/N$, which is small compared with the width $N^{-1/2}$ of the Gaussian, while $N^{-2/5}$ is large compared with it. Hence
\[
 \sum_{i\in I}\frac{t_i}{(\E Z)^2}\longrightarrow\lim_{N\to\infty}\frac N2\cdot\frac{\sqrt2}{\sqrt{2\pi N\frac{s-1}{s^2}}}\cdot\sqrt{\frac{2\pi}{NA}}=\frac1{\sqrt2}\sqrt{\frac{s^2}{(s-1)A}}=\sqrt{\frac{s-1}{s-2}} .
\]
With \eqref{eq:outside} this proves both statements. The last equality of the lemma holds because $\lambda_k\delta_k^2=\frac1{2k(s-1)^k}$ and $\sum_{k\ge1}\frac{y^k}{2k}=-\frac12\log(1-y)$.
\end{proof}

\subsection{Two planted matchings}\label{ss:two}
Under $\QQ_2$, give to each point and each edge a double colour $(e,f)$ in $\{\cm,\cf\}^2$: the first entry is $\cm$ if the edge is in $M$, and the second is $\cm$ if it is in $M'$. A cycle has now a double word $(x,y)$, with $x,y\in\{\cm,\cf\}^k$.

\begin{lemma}\label{lem:two}
Fix $K$. Under $\QQ_2$ the numbers of $k$-cycles of the different classes of double words, for $1\le k\le K$, converge jointly in law to independent Poisson variables. The class $\xi$ has the limiting mean
\[
 \frac1{2k}\sum_{(x,y)\in\xi}\frac{\wt x\,\wt y}{(s-1)^k} .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:overlap}, $\QQ_2(|M\cap M'|\in I)\to1$. So it suffices to prove the convergence under $\QQ_2$ conditioned on $|M\cap M'|=i$, along an arbitrary sequence $i=i(N)\in I_N$. Condition further on the points used by $M$ and by $M'$ at each vertex. There are $2i\sim N/s$ vertices with one point $(\cm,\cm)$ and $s-1$ points $(\cf,\cf)$, and $N-2i\sim N(s-1)/s$ vertices with one point $(\cm,\cf)$, one point $(\cf,\cm)$ and $s-2$ points $(\cf,\cf)$. The points of each double colour are paired uniformly and independently. We are in the situation of Lemma~\ref{lem:cycles}, with
\[
 \pi(\cm,\cm)=\frac1s,\qquad\pi(\cm,\cf)=\pi(\cf,\cm)=\frac{s-1}s,\qquad\pi(\cf,\cf)=\frac{s-1}s+\frac{(s-1)(s-2)}s=\frac{(s-1)^2}s .
\]
These are positive, and the numbers of points are even. The numbers of pairs of points are as follows. For the double colours $(\cm,\cm)$ and $(\cf,\cf)$, in either order, $\frac{s-1}s$. For $(\cm,\cf)$ and $(\cf,\cm)$, in either order, $\frac{s-1}s$. For one of $(\cm,\cf),(\cf,\cm)$ and $(\cf,\cf)$, in either order, $\frac{(s-1)(s-2)}s$. For $(\cf,\cf)$ twice,
\[
 \frac{(s-1)(s-2)}s+\frac{(s-1)(s-2)(s-3)}s=\frac{(s-1)(s-2)^2}s .
\]
The other pairs do not occur. Dividing by $\pi$ we get the matrix $T$ of Lemma~\ref{lem:cycles}. In the order $(\cm,\cm),(\cm,\cf),(\cf,\cm),(\cf,\cf)$ of the double colours,
\[
 T=\begin{pmatrix}
 0&0&0&\frac1{s-1}\\[2pt]
 0&0&1&\frac{s-2}{s-1}\\[2pt]
 0&1&0&\frac{s-2}{s-1}\\[2pt]
 s-1&s-2&s-2&\frac{(s-2)^2}{s-1}
 \end{pmatrix}=\frac1{s-1}\,\tau\otimes\tau ,
\]
that is, $T\bigl((e,f),(e',f')\bigr)=\tau(e,e')\tau(f,f')/(s-1)$, as one checks for each of the $16$ entries. So the product of the entries of $T$ along a double word $(x,y)$ of length $k$ is $\wt x\wt y/(s-1)^k$.
\end{proof}

\subsection{The total weight: proof of (a)}
We extend the definitions of $Y_k$, $Z_k$, $\omega$ and $\Om$ to pairings. For the pairs $(\pair,M)$ and $k\ge3$, $Z_k$ is the number of $k$-cycles whose word is not $(\cf,\dots,\cf)$, so $\omega$ is the product of $\rho(x)$ over the cycles of length between $3$ and $K$, where $x$ is the word of the cycle. Since each graph in $\Reg_s$ comes from the same number of pairings, $\E_s\Om^j=\E[\Om^j\mathbf 1_{\simple}]/\PP(\simple)$ for $j=1,2$, and
\begin{equation}\label{eq:ratio2}
 \E_sw^2=\frac{\E_s\Om^2}{(\E_s\Om)^2}=\frac{\PP(\simple)\,\E[\Om^2\mathbf 1_{\simple}]}{\E[\Om\mathbf 1_{\simple}]^2} .
\end{equation}

\emph{First moment.} By \eqref{eq:planted}, $\E[\Om\mathbf 1_{\simple}]/\E Z=\QQ_1[\omega\,\ind{Y_k\le R,\ 3\le k\le K}\mathbf 1_{\simple}]$. The function in the brackets is bounded by $C$ and depends only on the numbers of cycles of length at most $K$ of the different classes. So, by Lemma~\ref{lem:cycles}, for fixed $K$ and $R$ it has a limit as $N\to\infty$, namely the same expectation for the limiting Poisson variables. When $R\to\infty$ these limits increase, by monotone convergence, to the expectation without truncation. If $P$ is a Poisson variable with mean $\lambda$, then $\E\rho^P=\e^{\lambda(\rho-1)}$. Hence, using \eqref{eq:trace} for $k\le2$ and \eqref{eq:trace} and \eqref{eq:balance} for $k\ge3$,
\begin{align}
 \lim_{R\to\infty}\lim_{N\to\infty}\frac{\E[\Om\mathbf 1_{\simple}]}{\E Z}
 &=\exp\Bigl(-\sum_{k\le2}\lambda_k(1+\delta_k)+\sum_{k=3}^K\frac1{2k}\sum_x\wt x(\rho(x)-1)\Bigr)\notag\\
 &=\exp\Bigl(-\sum_{k\le2}\lambda_k(1+\delta_k)-\sum_{k=3}^K\lambda_k\delta_k\Bigr).\label{eq:first}
\end{align}
So, if $R$ is large enough in terms of $K$,
\begin{equation}\label{eq:lower}
 \E_s\Om\ge\E[\Om\mathbf 1_{\simple}]\ge c_3\,\E Z\qquad\text{for all large }N,\text{ with }c_3=c_3(s,K,R)>0 .
\end{equation}
In particular $\E_s\Om>0$.

\emph{Second moment.} The truncation in $\Om$ does not depend on the matching. So, by \eqref{eq:planted},
\[
 \frac{\E[\Om^2\mathbf 1_{\simple}]}{(\E Z)^2}=\frac{\E Z^2}{(\E Z)^2}\;\QQ_2\bigl[\omega(\pair,M)\,\omega(\pair,M')\,\ind{Y_k\le R,\ 3\le k\le K}\mathbf 1_{\simple}\bigr].
\]
The function in the brackets is bounded by $C^2$, and a cycle with double word $(x,y)$ contributes the factor $\rho(x)\rho(y)$. We argue as before, with Lemma~\ref{lem:two} in place of Lemma~\ref{lem:cycles}. By \eqref{eq:trace} and \eqref{eq:balance}, for $k\ge3$,
\[
 \frac1{2k}\sum_{x,y}\frac{\wt x\wt y}{(s-1)^k}\bigl(\rho(x)\rho(y)-1\bigr)=\frac{(s-1)^{2k}-(s-1)^{2k}(1+\delta_k)^2}{2k\,(s-1)^k}=\lambda_k\bigl(1-(1+\delta_k)^2\bigr),
\]
and for $k\le2$ the limiting mean number of $k$-cycles is $\lambda_k(1+\delta_k)^2$. With Lemma~\ref{lem:overlap},
\begin{multline}\label{eq:second}
 \lim_{R\to\infty}\lim_{N\to\infty}\frac{\E[\Om^2\mathbf 1_{\simple}]}{(\E Z)^2}\\
 =\exp\Bigl(\sum_{k\ge1}\lambda_k\delta_k^2-\sum_{k\le2}\lambda_k(1+\delta_k)^2+\sum_{k=3}^K\lambda_k\bigl(1-(1+\delta_k)^2\bigr)\Bigr).
\end{multline}

\emph{Conclusion.} Insert \eqref{eq:first}, \eqref{eq:second} and $\PP(\simple)\to\e^{-\lambda_1-\lambda_2}$ in \eqref{eq:ratio2}. For $k\le2$ the exponent contains $\lambda_k$ times $-1-(1+\delta_k)^2+2(1+\delta_k)=-\delta_k^2$. For $3\le k\le K$ it contains $\lambda_k$ times $1-(1+\delta_k)^2+2\delta_k=-\delta_k^2$. So
\begin{equation}\label{eq:var}
 \lim_{R\to\infty}\lim_{N\to\infty}\E_sw^2=\exp\Bigl(\sum_{k>K}\lambda_k\delta_k^2\Bigr)=\exp\Bigl(\sum_{k>K}\frac1{2k(s-1)^k}\Bigr).
\end{equation}
Since $\E_sw=1$, we have $\E_s(w-1)^2=\E_sw^2-1$. Given $\eps$, we choose $K$ such that the right side of \eqref{eq:var} is less than $1+\eps$. Then (a) holds for every sufficiently large $R$ and for $N\ge N_0(R)$.

\subsection{The remaining graph: proof of (b)}\label{ss:remaining}
Put $d=s-1\ge2$. The map $(G,M)\mapsto(G\setminus M,M)$ is a bijection from the pairs formed by $G\in\Reg_s$ and a perfect matching $M$ of $G$ to the pairs formed by $F\in\Reg_d$ and a perfect matching $M$ of $K_N$ disjoint from $F$. Hence, if $(G,M)$ has law $\QQ$, the law of $F=G\setminus M$ has density $h/\E_dh$ with respect to $\mu_d$, where
\begin{equation}\label{eq:h}
 h(F)=\E_M\Bigl[\ind{M\cap F=\emptyset}\,\ind{Y_k(F\cup M)\le R,\ 3\le k\le K}\prod_{k=3}^Kr_k^{Z_k(F\cup M,M)}\Bigr]\in[0,C]
\end{equation}
and $M$ is a uniform perfect matching of $K_N$. We have to show that $h$ is almost constant on most of $\Reg_d$.

For $F\in\Reg_d$ and $M$ as above, consider $F\cup M$ as a multigraph, in which a common edge of $F$ and $M$ is a double edge. Give the colour $\cf$ to the edges of $F$ and $\cm$ to those of $M$. Let $X_2=|M\cap F|$ and, for $3\le k\le K$, let $X_k$ be the number of $k$-cycles of this multigraph with at least one edge of colour $\cm$. Put
\[
 \eta_2=\frac d2,\qquad\eta_k=\frac{(s-1)^k+(-1)^k-(s-2)^k}{2k}\quad(k\ge3).
\]
Let $\mathcal F_N$ be the set of the graphs in $\Reg_d$ that contain at most $\log N$ cycles of length at most $2K$. By Lemma~\ref{lem:cycles} (with $d$ points at each vertex) the expected number of such cycles in a random pairing is bounded, and the pairing is simple with a probability bounded below. So $\mu_d(\mathcal F_N)\to1$, by Markov's inequality.

\begin{lemma}\label{lem:added}
Fix $K$, and let $F_N\in\mathcal F_N$ for each $N$. Then $(X_2,\dots,X_K)$ converges in law to a vector $(P_2,\dots,P_K)$ of independent Poisson variables with means $\eta_2,\dots,\eta_K$. Consequently the supremum over $F\in\mathcal F_N$ of the total variation distance between the law of $(X_2,\dots,X_K)$ and the law of $(P_2,\dots,P_K)$ tends to $0$.
\end{lemma}
\begin{proof}
The second statement follows from the first, applied to graphs $F_N$ for which the supremum is attained. For the first we verify \eqref{eq:factorial}.

\emph{Means.} Consider rooted cycles of $F\cup M$ with a given word $x\ne(\cf,\dots,\cf)$ of length $k$, $2\le k\le K$. Two edges of $M$ have no common vertex. So we may assume that no two cyclically consecutive letters of $x$ are $\cm$; for the other words there are no cycles, and $\wt x=0$. Let $j\ge1$ be the number of letters $\cm$. Removing the edges of $M$ from the cycle leaves $j$ vertex-disjoint oriented paths of $F$ with $\ell_1,\dots,\ell_j\ge1$ edges, $\ell_1+\dots+\ell_j=k-j$.

The number of non-backtracking walks with $\ell$ edges in $F$ is $Nd(d-1)^{\ell-1}$. If $\ell\le K$ and such a walk is not a path, it contains a cycle of $F$ of length at most $K$ and stays at distance at most $K$ from it. Since $F\in\mathcal F_N$, there are $O(\log N)$ such walks. So $F$ has $Nd(d-1)^{\ell-1}+O(\log N)$ oriented paths with $\ell$ edges. The number of $j$-tuples of paths with the lengths $\ell_i$ that are not vertex-disjoint is $O(N^{j-1})$. Finally, the $j$ edges that have to belong to $M$ have $2j$ distinct ends, so they all belong to $M$ with probability $((N-1)(N-3)\cdots(N-2j+1))^{-1}=N^{-j}(1+O(1/N))$. The expected number of rooted cycles with word $x$ therefore tends to
\[
 \prod_{i=1}^jd(d-1)^{\ell_i-1}=\wt x ,
\]
since $\tau(\cm,\cf)=1$, $\tau(\cf,\cm)=s-1=d$ and $\tau(\cf,\cf)=s-2=d-1$. The limit does not depend on the graphs $F_N$. Dividing by $2k$ and summing over $x\ne(\cf,\dots,\cf)$ we get the means $\eta_k$ for $k\ge3$, by \eqref{eq:trace}. For $k=2$ the words are $(\cm,\cf)$ and $(\cf,\cm)$, and the mean is $\frac14(d+d)=\eta_2$.

\emph{Factorial moments.} We have to compute the expected number of ordered lists of distinct cycles, each with at least one edge of $M$, of given lengths. The lists of pairwise vertex-disjoint cycles contribute the product of the means, up to $o(1)$, by the same computation. We show that the other lists contribute $o(1)$.

Let $U$ be the union of the cycles of a list. Every vertex of $U$ is on an edge of colour $\cf$ of $U$. Let $T_1,\dots,T_q$ be the components of the graph formed by the edges of colour $\cf$ of $U$, and let $j$ be the number of edges of colour $\cm$. Contract each $T_i$ to a point. This gives a multigraph $U^*$ with $q$ vertices and $j$ edges. A cycle of the list has an edge of $M$; if it meets $T_i$, it contains a path of $T_i$ of length at least $1$ preceded and followed by edges of $M$, which are incident to the two distinct ends of this path. So every vertex of $U^*$ has degree at least $2$ (a loop counts twice), and $j\ge q$. There are $O(1)$ shapes for $U$. As $F$ has bounded degree, a connected subgraph $T_i$ of a given shape has $O(N)$ positions in $F$. So there are $O(N^q)$ positions for a given shape, and the probability that the required $j$ edges belong to $M$ is $O(N^{-j})$.

If $j>q$, the contribution is $O(1/N)$. Suppose that $j=q$. Then all the degrees in $U^*$ are $2$, so each component of $U^*$ is a cycle (possibly a loop or a double edge), and each $T_i$ has exactly two vertices incident to edges of $M$ in $U$. By assumption two distinct cycles $\Gamma\ne\Gamma'$ of the list have a common vertex. They lie in the same component $U_0$ of $U$. A cycle of the list that meets some $T_i$ uses both edge ends of colour $\cm$ at $T_i$, and the part of it in $T_i$ is one path that joins the two corresponding vertices. Following the cycle we see that it contains all the edges of colour $\cm$ of $U_0$ and meets all the $T_i$ in $U_0$. This holds for $\Gamma$ and for $\Gamma'$. So they have the same edges of colour $\cm$, and there is an $i$ such that their paths in $T_i$ are different paths with the same ends, of length less than $K$. Then $T_i$ contains a cycle of $F$ of length at most $2K$. As $F\in\mathcal F_N$, this component has only $O(\log N)$ positions, and the contribution is $O(N^{q-1}\log N\cdot N^{-q})=o(1)$.
\end{proof}

For $y=(y_3,\dots,y_K)\in\mathbb Z_{\ge0}^{K-2}$ and $x=(x_2,\dots,x_K)$ put
\[
 f_y(x)=\ind{x_2=0}\prod_{k=3}^Kr_k^{x_k}\,\ind{x_k+y_k\le R}\in[0,C],\qquad \psi_R(y)=\E f_y(P_2,\dots,P_K).
\]
When $M\cap F=\emptyset$ we have $Z_k(F\cup M,M)=X_k$ and $Y_k(F\cup M)=Y_k(F)+X_k$. So, with $Y(F)=(Y_3(F),\dots,Y_K(F))$, \eqref{eq:h} becomes $h(F)=\E_Mf_{Y(F)}(X_2,\dots,X_K)$. All the functions $f_y$ are bounded by the same constant $C$. Therefore Lemma~\ref{lem:added} gives, for fixed $K$ and $R$,
\begin{equation}\label{eq:uniform}
 \sup_{F\in\mathcal F_N}\bigl|h(F)-\psi_R(Y(F))\bigr|\longrightarrow0\qquad(N\to\infty).
\end{equation}
By monotone convergence, for every $y$, as $R\to\infty$,
\[
 \psi_R(y)\uparrow\psi_\infty:=\e^{-d/2}\prod_{k=3}^K\e^{\eta_k(r_k-1)}>0 ,
\]
and the limit does not depend on $y$. Under $\mu_d$ the vector $Y(F)$ converges in law to a vector $Y^\infty$ of independent Poisson variables, by the remark after Lemma~\ref{lem:cycles}, applied to $d\ge2$ in place of $s$. Since $\mu_d(\mathcal F_N)\to1$ and $0\le h,\psi_R\le C$, we obtain for fixed $R$
\[
 \lim_{N\to\infty}\E_d|h-\psi_\infty|=\E|\psi_R(Y^\infty)-\psi_\infty| ,
\]
and the right side tends to $0$ as $R\to\infty$, by dominated convergence, because $0\le\psi_R\le\psi_\infty$. Here $K$, and with it $\psi_\infty$, is fixed. Finally
\[
 \TV(F,\mu_d)=\frac12\E_d\Bigl|\frac h{\E_dh}-1\Bigr|\le\frac{\E_d|h-\psi_\infty|+|\psi_\infty-\E_dh|}{2\,\E_dh}\le\frac{\E_d|h-\psi_\infty|}{\psi_\infty-\E_d|h-\psi_\infty|},
\]
where the last step holds as soon as the last denominator is positive. So for the value of $K$ chosen in the proof of (a), (b) holds for every sufficiently large $R$ and for $N\ge N_0(R)$. We now fix $R$ such that (a), (b) and \eqref{eq:lower} hold.

\subsection{The edge at a vertex: proof of (c)}\label{ss:star}
Let $G\in\Reg_s$ with $w(G)\ge\frac12$, and write $\kappa(e)=\kappa(G,\{M\ni e\})$ for the edges $e$ of $G$. Let $M,M'$ be independent with law $\kappa(G,\cdot)$. Since $\sum_e\kappa(e)=\frac N2$ and $G$ has $\frac{sN}2$ edges,
\[
 \Delta(G):=\sum_{e\in G}\Bigl(\kappa(e)-\frac1s\Bigr)^2=\sum_e\kappa(e)^2-\frac2s\cdot\frac N2+\frac{sN}2\cdot\frac1{s^2}=\E|M\cap M'|-\frac N{2s} .
\]
If $|M\cap M'|\in I$, then $|M\cap M'|-\frac N{2s}\le N^{3/5}$; otherwise we use $|M\cap M'|\le\frac N2$. The probability of each pair $(M,M')$ is $\omega(G,M)\omega(G,M')/\Om(G)^2\le4C^2/(\E_s\Om)^2\le4C^2/(c_3\,\E Z)^2$, by \eqref{eq:C} and \eqref{eq:lower}. Hence
\[
 \E_s\bigl[\ind{w\ge\tfrac12}\Delta\bigr]\le N^{3/5}+\frac N2\cdot\frac{4C^2}{c_3^2(\E Z)^2}\cdot\frac1{\PP(\simple)}\sum_{i\notin I}t_i=o(N),
\]
by the first statement of Lemma~\ref{lem:overlap}. With the Cauchy--Schwarz inequality,
\[
 \E_s\Bigl[\ind{w\ge\tfrac12}\sum_{e\in G}\Bigl|\kappa(e)-\frac1s\Bigr|\Bigr]\le\Bigl(\frac{sN}2\;\E_s\bigl[\ind{w\ge\tfrac12}\Delta\bigr]\Bigr)^{1/2}=o(N).
\]
The left side is half the sum over the vertices $v$ of the quantity in (c). By symmetry this quantity does not depend on $v$: $\mu_s$ is invariant under the permutations of $[N]$, and so are the definitions of $\omega$, $\Om$, $w$ and $\kappa$. So it is $o(1)$. This completes the proof of Proposition~\ref{prop:weight}.\qed

\subsection{Chains}\label{ss:chain}
Proposition~\ref{prop:weight} provides a random way to go from degree $s$ to degree $s-1$. We include the possibility of failure by adding a state $\fail$. Let $\mathcal K_s$ be the following random map from $\Reg_s\cup\{\fail\}$ to $\Reg_{s-1}\cup\{\fail\}$. If $G\in\Reg_s$ and $\Om(G)>0$, choose $M$ with law $\kappa(G,\cdot)$ and put $\mathcal K_s(G)=G\setminus M$; if $\Om(G)=0$ or $G=\fail$, the result is $\fail$. For $G\in\Reg_s$ and a vertex $v$ put
\[
 \Phi_{s,v}(G)=\sum_{u\in N_G(v)}\Bigl|\kappa\bigl(G,\{M\ni uv\}\bigr)-\frac1s\Bigr|\ \text{ if }\Om(G)>0,\qquad\Phi_{s,v}(G)=2\ \text{ if }\Om(G)=0 .
\]
In all cases $0\le\Phi_{s,v}\le2$.

\begin{lemma}\label{lem:step}
For every $s\ge3$ and every $\eps>0$ one can choose $K$, $R$ and $N_0$ such that for every even $N\ge N_0$:
\begin{enumerate}
\item[(i)] if $G$ has law $\mu_s$, then $\mathcal K_s(G)$ is within $\eps$ of $\mu_{s-1}$;
\item[(ii)] $\E_s\Phi_{s,v}\le\eps$ for every vertex $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:weight} with some $\eps'\le1$ in place of $\eps$. Under $\QQ$ the graph $G$ has law $w\mu_s$, for which $\Om(G)>0$ almost surely, and $\mathcal K_s(G)=G\setminus M$ is within $\eps'$ of $\mu_{s-1}$. The distance between $\mu_s$ and $w\mu_s$ is $\frac12\E_s|w-1|\le\frac12\sqrt{\eps'}$. So the distance in (i) is at most $\frac12\sqrt{\eps'}+\eps'$. By Chebyshev's inequality $\mu_s(w<\frac12)\le4\eps'$, so $\E_s\Phi_{s,v}\le\eps'+8\eps'$. Choose $\eps'$ small.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:evenbounded}]
\emph{The case $a\ge2$.} Let $\eps'=\eps/t$ and choose the parameters of $\mathcal K_t,\mathcal K_{t-1},\dots,\mathcal K_{a+1}$ according to Lemma~\ref{lem:step}, with $\eps'$ in place of $\eps$. This is possible since all these degrees are at least $3$. Let $G_t$ have law $\mu_t$ and $G_{j-1}=\mathcal K_j(G_j)$ for $j=t,\dots,a+1$, with independent choices. Random maps do not increase distances, so by induction $G_j$ is within $(t-j)\eps'$ of $\mu_j$. In particular $G_a$ is within $\eps$ of $\mu_a$. If $G_a\ne\fail$, then $G_a\subset G_{a+1}\subset\dots\subset G_t$. Apply Lemma~\ref{lem:glue} to the pair $(G_a,G_t)$, with errors $\eps$ and $0$. It gives a random graph $G_1$ of law $\mu_a$ with $\PP(G_1\ne G_a)\le\eps$, and $G_t$ has law $\mu_t$. If $G_1=G_a$, then $G_a\ne\fail$ and $G_1\subset G_t$.

\emph{The case $a=1$.} Then $t\ge3$. Let $G$ have law $\mu_t$. By Proposition~\ref{prop:weight}(a), $w(G)>0$ with probability at least $1-\eps$ for $N$ large, and in this case $G$ has a perfect matching. Choose $G_1$ uniformly among the perfect matchings of $G$ if there are any, and otherwise uniformly among the perfect matchings of $K_N$. The law of $G_1$ is invariant under the permutations of $[N]$, which act transitively on the perfect matchings of $K_N$. So it is exactly $\mu_1$, and $\PP(G_1\subset G)\ge1-\eps$. (This case is \cite[Remark~1.3]{GIM}.)
\end{proof}

\section{Sparse graphs, \texorpdfstring{$N$}{N} odd}\label{sec:odd}

In this section $N$ is odd. All degrees of regular graphs on $[N]$ are then even. We pass from $N+1$ vertices to $N$ vertices.

\subsection{Deleting a vertex}
Let $v=N+1$ be an additional vertex and let $s\ge2$ be even. Consider pairs $(G',m)$, where $G'\in\Reg_{N+1,s}$ is a graph on $[N]\cup\{v\}$ and $m$ is a perfect matching of the set $N_{G'}(v)$, which has $s$ elements; the edges of $m$ need not belong to $G'$. The pair is \emph{good} if $m$ and $G'$ have no common edge. In this case put
\[
 \Lambda(G',m)=(G'-v)+m ,
\]
the graph obtained by deleting $v$ and adding the edges of $m$. Every neighbour of $v$ loses one edge and gains one, so this is an $s$-regular graph on $[N]$. By the \emph{ideal law} on the pairs we mean the uniform law: $G'$ has law $\mu_{N+1,s}$, and $m$ is uniform given $G'$.

\begin{lemma}\label{lem:delete}
Let $s\ge2$ be even and $N\ge4s+10$.
\begin{enumerate}
\item[(i)] The map $(G',m)\mapsto(\Lambda(G',m),m)$ is a bijection from the good pairs to the pairs $(G,m)$ in which $G\in\Reg_{N,s}$ and $m$ is a set of $\frac s2$ pairwise disjoint edges of $G$.
\item[(ii)] Under the ideal law the pair $(G',m)$ is good with probability at least $1-s^2/N$.
\item[(iii)] Let $(G',m)$ be within $\eta$ of the ideal law, and let $G$ be a random graph on $[N]$ that equals $\Lambda(G',m)$ whenever $(G',m)$ is good. Then $G$ is within $\eta+2s^2/N$ of $\mu_{N,s}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The inverse map removes the edges of $m$ from $G$ and joins $v$ to their $s$ ends. The result is $s$-regular, and it contains no edge of $m$.

(ii) The expected number of edges of $m$ in $G'$, given $G'$, is $\frac1{s-1}$ times the number of edges of $G'$ inside $N_{G'}(v)$, because each pair of elements of $N_{G'}(v)$ is in $m$ with probability $\frac1{s-1}$. By symmetry, the probability
\[
 q=\PP\bigl(u_1u_2\in G'\mid vu_1,vu_2\in G'\bigr)
\]
is the same for all pairs $u_1\ne u_2$ in $[N]$. So the expected number of edges inside $N_{G'}(v)$ is $\binom s2q$, and the expected number of edges of $m$ in $G'$ is $\frac s2q$.

We bound $q$ by switching. Let $\mathcal A$ be the set of the graphs in $\Reg_{N+1,s}$ that contain $vu_1$, $vu_2$ and $u_1u_2$, and let $\mathcal B$ be the set of those that contain $vu_1$ and $vu_2$ but not $u_1u_2$. Given a graph in $\mathcal A$, choose an oriented edge $(x,y)$ of it such that $x,y\notin\{u_1,u_2,v\}$, $x$ is not adjacent to $u_1$ and $y$ is not adjacent to $u_2$, and replace the edges $u_1u_2$ and $xy$ by $u_1x$ and $u_2y$. The result is in $\mathcal B$. There are $s(N+1)$ oriented edges; at most $6s$ of them have an end in $\{u_1,u_2,v\}$, and at most $2s^2$ violate one of the last two conditions. So there are at least $s(N+1)-6s-2s^2$ choices. Conversely, a graph in $\mathcal B$ is obtained in at most $s^2$ ways, since $x$ is a neighbour of $u_1$ and $y$ is a neighbour of $u_2$. Hence
\[
 q\le\frac{|\mathcal A|}{|\mathcal B|}\le\frac{s^2}{s(N+1)-6s-2s^2}=\frac s{N-5-2s}\le\frac{2s}N ,
\]
because $N\ge4s+10$. (If $\mathcal A$ is empty there is nothing to prove.) So $(G',m)$ is not good with probability at most $\frac s2q\le s^2/N$.

(iii) For $G\in\Reg_{N,s}$ let $\nu(G)$ be the number of sets of $\frac s2$ pairwise disjoint edges of $G$. The graph $G$ has $\frac{sN}2$ edges and $N\binom s2$ pairs of edges with a common vertex. So two different edges chosen at random have a common vertex with probability
\[
 \frac{N\binom s2}{\binom{sN/2}2}=\frac{4(s-1)}{sN-2}\le\frac4N .
\]
A random set of $\frac s2$ edges contains at most $s^2/8$ pairs. Hence
\[
 \Bigl(1-\frac{s^2}{2N}\Bigr)\binom{sN/2}{s/2}\le\nu(G)\le\binom{sN/2}{s/2} .
\]
Under the ideal law conditioned on the event that the pair is good, $\Lambda(G',m)$ has by (i) a law proportional to $\nu$. Its density with respect to $\mu_{N,s}$ is therefore at least $1-\frac{s^2}{2N}$, and its distance from $\mu_{N,s}$ is at most $\frac{s^2}{2N}$. With (ii), the distance of $G$ from $\mu_{N,s}$ is at most $\eta+\frac{s^2}N+\frac{s^2}{2N}$.
\end{proof}

\subsection{Transferring a nested pair}
\begin{lemma}\label{lem:transfer}
Let $2\le d_1<d_2$ be even and $N\ge4d_2+10$. Let $F'\subset G'$ be random graphs on $[N]\cup\{v\}$, regular of degrees $d_1$ and $d_2$. Suppose that
\begin{itemize}
\item $F'$ is within $\eta$ of $\mu_{N+1,d_1}$;
\item $(G',N_{F'}(v))$ is within $\eta$ of the law of a pair $(G^\circ,S^\circ)$, where $G^\circ$ has law $\mu_{N+1,d_2}$ and, given $G^\circ$, $S^\circ$ is a uniform subset with $d_1$ elements of $N_{G^\circ}(v)$.
\end{itemize}
Then $(d_1,d_2)$ is $(3\eta+5d_2^2/N)$-nested on $N$ vertices.
\end{lemma}
\begin{proof}
Let $S=N_{F'}(v)\subset N_{G'}(v)$. Given $(F',G')$, choose independently a uniform perfect matching $m_1$ of $S$ and a uniform perfect matching $m_2$ of $N_{G'}(v)\setminus S$, and let $m=m_1\cup m_2$.

Given $F'$, the matching $m_1$ is uniform on the perfect matchings of $N_{F'}(v)$. So $(F',m_1)$ is within $\eta$ of the ideal law for the degree $d_1$. The law of $m$ given $(F',G')$ depends only on $(G',S)$. If we apply the same construction to $(G^\circ,S^\circ)$, the law of the matching obtained, given $G^\circ$, is invariant under the permutations of $N_{G^\circ}(v)$. These act transitively on the perfect matchings of this set, so the matching is uniform. Hence $(G',m)$ is within $\eta$ of the ideal law for the degree $d_2$.

If $(G',m)$ is good, then $(F',m_1)$ is good, since $m_1\subset m$ and $F'\subset G'$, and
\[
 \Lambda(F',m_1)=(F'-v)+m_1\subset(G'-v)+m=\Lambda(G',m).
\]
By Lemma~\ref{lem:delete}(ii), $(G',m)$ is good with probability at least $1-\eta-d_2^2/N$. Put $F=\Lambda(F',m_1)$ whenever $(F',m_1)$ is good, also if $(G',m)$ is not good, and let $F$ be an arbitrary graph on $[N]$ otherwise. Put $G=\Lambda(G',m)$ whenever $(G',m)$ is good, and let $G$ be arbitrary otherwise. So $F\subset G$ if $(G',m)$ is good. By Lemma~\ref{lem:delete}(iii), $F$ and $G$ are within $\eta+2d_1^2/N$ and $\eta+2d_2^2/N$ of $\mu_{N,d_1}$ and $\mu_{N,d_2}$. Lemma~\ref{lem:glue} replaces them by graphs $G_1$, $G_2$ with these laws, and $\PP(G_1\not\subset G_2)$ is at most the sum of the three errors, $(\eta+d_2^2/N)+(\eta+2d_1^2/N)+(\eta+2d_2^2/N)$.
\end{proof}

\subsection{Slowly growing degrees}
Recall that $b=\lfloor N^{1/200}\rfloor$.

\begin{proposition}\label{prop:oddslow}
For every $\eps>0$ there are $D_0$ and $N_0$ such that, for every odd $N\ge N_0$, all pairs $(d_1,d_2)$ of even numbers with $D_0\le d_1\le d_2\le2b$ are $\eps$-nested.
\end{proposition}
\begin{proof}
We may assume that $d_1<d_2$. Take a uniform ordered one-factorization $(M_1,\dots,M_N)$ of the complete graph on $[N]\cup\{v\}$ and let $F'=H_{d_1}$ and $G'=H_{d_2}$, in the notation of Proposition~\ref{prop:colours}. If $D_0$ and $N$ are large enough, that proposition shows that $F'$ and $G'$ are within $\eps/6$ of $\mu_{N+1,d_1}$ and $\mu_{N+1,d_2}$.

The law of the one-factorization is invariant under the permutations of the numbers $1,\dots,d_2$ of the first $d_2$ matchings, and these permutations do not change $G'$. The set $N_{F'}(v)$ consists of the vertices $u$ such that the number of the matching containing $uv$ is at most $d_1$. So, given $G'$, it is a uniform subset with $d_1$ elements of $N_{G'}(v)$, exactly. Hence $(G',N_{F'}(v))$ is within $\eps/6$ of the law of $(G^\circ,S^\circ)$ in Lemma~\ref{lem:transfer}. By this lemma, $(d_1,d_2)$ is $(\frac\eps2+\frac{20b^2}N)$-nested, and $b^2/N\to0$.
\end{proof}

\subsection{Bounded degrees}
\begin{proposition}\label{prop:oddbounded}
Let $2\le a<t$ be fixed even integers. For every $\eps>0$ there is $N_0$ such that $(a,t)$ is $\eps$-nested for every odd $N\ge N_0$.
\end{proposition}
\begin{proof}
We use the chain of Subsection~\ref{ss:chain} on the set $[N]\cup\{v\}$, whose number of elements is even. Let $\eps'>0$ be small, to be chosen in terms of $\eps$ and $t$. Choose the parameters of $\mathcal K_t,\dots,\mathcal K_{a+1}$ according to Lemma~\ref{lem:step} for $\eps'$; all these degrees are at least $3$. Let $G_t$ have law $\mu_t=\mu_{N+1,t}$ and $G_{j-1}=\mathcal K_j(G_j)$ for $j=t,\dots,a+1$. As before,
\begin{equation}\label{eq:chain}
 G_j\text{ is within }(t-j)\eps'\text{ of }\mu_j\qquad(a\le j\le t).
\end{equation}

\emph{The neighbours of $v$.} We define distinct elements $u_t,u_{t-1},\dots,u_{a+1}$ of $N_{G_t}(v)$. Let $a<j\le t$ and suppose that $u_t,\dots,u_{j+1}$ are defined. Let $B_j=N_{G_t}(v)\setminus\{u_t,\dots,u_{j+1}\}$, a set with $j$ elements. If $G_{j-1}\ne\fail$, let $u_j$ be the vertex such that $vu_j$ is the edge at $v$ of the perfect matching $G_j\setminus G_{j-1}$. If $G_{j-1}=\fail$, choose $u_j$ uniformly in $B_j$, independently of everything else. As long as $G_j\ne\fail$ we have $N_{G_j}(v)=B_j$, so $u_j\in B_j$ in both cases.

Let $\mathcal L_j$ be the law of $(G_t,u_t,\dots,u_j)$. Let $\mathcal I_j$ be the ideal law, in which $G_t$ has law $\mu_t$ and $(u_t,\dots,u_j)$ is a uniform sequence of distinct elements of $N_{G_t}(v)$. We claim that
\begin{equation}\label{eq:induction}
 \TV(\mathcal L_j,\mathcal I_j)\le\TV(\mathcal L_{j+1},\mathcal I_{j+1})+\tfrac12\,\E\bigl[\Phi_{j,v}(G_j)\,\ind{G_j\ne\fail}\bigr],
\end{equation}
where $\mathcal L_{t+1}=\mathcal I_{t+1}$ is the law $\mu_t$ of $G_t$. Let $\mathcal H_j$ be the collection of the variables $G_t,\dots,G_j$ and $u_t,\dots,u_{j+1}$. Given $\mathcal H_j$ with $G_j\ne\fail$ and $\Om(G_j)>0$, the vertex $u_j$ takes the value $u\in B_j$ with probability $\kappa(G_j,\{M\ni uv\})$, and the distance of this law from the uniform law on $B_j$ is $\frac12\Phi_{j,v}(G_j)$. If $G_j=\fail$ or $\Om(G_j)=0$, then $u_j$ is uniform in $B_j$. Let $u_j^*$ be uniform in $B_j$ given $\mathcal H_j$, and let $\mathcal L_j^*$ be the law of $(G_t,u_t,\dots,u_{j+1},u_j^*)$. Then
\[
 \TV(\mathcal L_j,\mathcal L^*_j)\le\tfrac12\,\E\bigl[\Phi_{j,v}(G_j)\,\ind{G_j\ne\fail}\bigr].
\]
The set $B_j$ depends only on $(G_t,u_t,\dots,u_{j+1})$. So $\mathcal L_j^*$ is obtained from $\mathcal L_{j+1}$, and $\mathcal I_j$ from $\mathcal I_{j+1}$, by the same random map: add a uniform element of $B_j$. Therefore $\TV(\mathcal L_j^*,\mathcal I_j)\le\TV(\mathcal L_{j+1},\mathcal I_{j+1})$, and \eqref{eq:induction} follows.

Lemma~\ref{lem:step}(ii) concerns a graph with law $\mu_j$. As $0\le\Phi_{j,v}\le2$, we get from \eqref{eq:chain}
\[
 \E\bigl[\Phi_{j,v}(G_j)\,\ind{G_j\ne\fail}\bigr]\le\E_j\Phi_{j,v}+2(t-j)\eps'\le(1+2t)\eps'.
\]
Summing \eqref{eq:induction} over $a<j\le t$ we find that $\TV(\mathcal L_{a+1},\mathcal I_{a+1})\le t(1+2t)\eps'/2\le2t^2\eps'$.

\emph{Conclusion.} Let $S=N_{G_t}(v)\setminus\{u_t,\dots,u_{a+1}\}$. Under $\mathcal I_{a+1}$ it is, given $G_t$, a uniform subset of $N_{G_t}(v)$ with $a$ elements. So $(G_t,S)$ is within $2t^2\eps'$ of the law of $(G^\circ,S^\circ)$ in Lemma~\ref{lem:transfer}, with $d_1=a$ and $d_2=t$. By \eqref{eq:chain}, $G_a=\fail$ has probability at most $t\eps'$. Condition on the event $G_a\ne\fail$. This changes all laws by at most $t\eps'$, and on this event $G_a\subset G_t$ and $S=N_{G_a}(v)$. So $F'=G_a$ and $G'=G_t$ satisfy the hypotheses of Lemma~\ref{lem:transfer} with $\eta=3t^2\eps'$. The pair $(a,t)$ is $(9t^2\eps'+5t^2/N)$-nested, and this is at most $\eps$ if $\eps'=\eps/(18t^2)$ and $N$ is large.
\end{proof}

\section{Proof of Theorem \ref{thm:pair}}\label{sec:assembly}

Let $0<\eps\le1$, and let $(d_1,d_2)$ be as in Theorem~\ref{thm:pair}. We show that $(d_1,d_2)$ is $\eps$-nested if $N\ge N_0(\eps)$. By Lemma~\ref{lem:nest}(iv) we may assume that
\[
 1\le d_1<d_2\le N-2 .
\]
We cut the interval of degrees at a few \emph{pivots}, and apply transitivity (Lemma~\ref{lem:nest}(ii)) at the pivots that lie strictly between $d_1$ and $d_2$. Each piece is a pair of degrees between two consecutive pivots, and is treated by one of the results above, with $\eps/5$ in place of $\eps$. Table~\ref{tab:cases} summarises the cases.

\begin{table}[ht]
\centering
\begin{tabular}{@{}l l l@{}}
\toprule
both degrees in & $N$ even & $N$ odd\\
\midrule
$[1,D_0]$ & Proposition~\ref{prop:evenbounded}, except $(1,2)$ & Proposition~\ref{prop:oddbounded}\\
$[D_0,2b]$ & Corollary~\ref{cor:evenlarge} & Proposition~\ref{prop:oddslow}\\
$[2b,N-1-2b]$ & Corollary~\ref{cor:evenlarge} & Corollary~\ref{cor:oddlarge}\\
$[N-1-2b,N-1-D_0]$ & Corollary~\ref{cor:evenlarge} & complements of the second line\\
$[N-1-D_0,N-2]$ & complements of the first line & complements of the first line\\
\bottomrule
\end{tabular}
\medskip
\caption{The pieces of the proof. For $N$ odd all the degrees are even.}\label{tab:cases}
\end{table}

\subsection{\texorpdfstring{$N$}{N} even}
Let $D_0\ge3$ be at least the constant of Corollary~\ref{cor:evenlarge} for $\eps/5$. It depends only on $\eps$. The pivots are $D_0$ and $N-1-D_0$; we take $N$ so large that $D_0<N-1-D_0$.

If $D_0\le d_1<d_2\le N-1-D_0$, Corollary~\ref{cor:evenlarge} applies.

If $d_2\le D_0$, then $(d_1,d_2)$ is one of finitely many pairs, and it is not $(1,2)$. Proposition~\ref{prop:evenbounded} applies to each of them, with a value of $N_0$ that depends on the pair; we take the largest one.

If $d_1\ge N-1-D_0$, then $(N-1-d_2,N-1-d_1)$ is a pair of degrees in $[1,D_0]$. It is not $(1,2)$, since $(d_1,d_2)\ne(N-3,N-2)$. Conclude with the preceding case and Lemma~\ref{lem:nest}(iii).

In all the other cases at least one pivot lies strictly between $d_1$ and $d_2$, and we cut there. We obtain at most three pieces, each of which is of one of the three types above. No piece is an excluded pair: the ends of a piece are pivots, $d_1$ or $d_2$, and the pivots lie in $[3,N-4]$, so a piece equal to $(1,2)$ or $(N-3,N-2)$ would be the pair $(d_1,d_2)$ itself.

\subsection{\texorpdfstring{$N$}{N} odd}
Now $d_1$ and $d_2$ are even, and $N-1$ is even. Let $D_0\ge4$ be an even number, at least the constant of Proposition~\ref{prop:oddslow} for $\eps/5$. We take $N$ so large that $D_0<2b<N-1-2b<N-1-D_0$. These four even numbers are the pivots. By transitivity it suffices to treat the pairs of even degrees that lie between two consecutive pivots, or before the first one, or after the last one; there are at most five pieces.

Pairs in $[2,D_0]$ are treated by Proposition~\ref{prop:oddbounded}, for finitely many pairs; those in $[D_0,2b]$ by Proposition~\ref{prop:oddslow}; those in $[2b,N-1-2b]$ by Corollary~\ref{cor:oddlarge}. The map $(d_1,d_2)\mapsto(N-1-d_2,N-1-d_1)$ exchanges the remaining two intervals with the first two, where a degree $N-1$ does not occur because $d_2\le N-2$. Conclude with Lemma~\ref{lem:nest}(iii). The proof of Theorem~\ref{thm:pair} is complete.\qed

\section{All degrees at once}\label{sec:chain}

In this section we prove Theorems~\ref{thm:chain} and~\ref{thm:rate}. Throughout, $D=N-1$, $b=\lfloor N^{1/200}\rfloor$, and
\[
 a=1\ \text{ if $N$ is even},\qquad a=2\ \text{ if $N$ is odd}.
\]
A degree $d\in\{0,\dots,D\}$ is \emph{admissible} if $Nd$ is even. If $d<D$ is admissible, the next admissible degree is $d+a$. Note that $Na$ is even, and that $D-d$ is admissible if $d$ is, because $ND$ is even. For a graph $G$ let $Z_a(G)$ be the number of its $a$-factors. For an admissible $j$ such that $\E_jZ_a>0$ let
\begin{equation}\label{eq:bias}
 \bias_j=\tfrac12\,\E_j\Bigl|\frac{Z_a}{\E_jZ_a}-1\Bigr| .
\end{equation}
We also compare $Z_a$ with an explicit number. With $c$ and $W$ as in Section~\ref{sec:unbounded}, and $W(0)=1$, put for $a\le j\le D$
\begin{equation}\label{eq:Bj}
 B_j=c\,\frac{W(j)}{W(j-a)}\,\e^{u/N},\qquad u=-\tfrac16\ \text{ if }a=1,\qquad u=-\tfrac5{24}\ \text{ if }a=2 .
\end{equation}
Since $W(1)=W(2)=1$, this is the number $B(j,a)\,\e^{u(a)/N}$ of \BD{(3.1)}. From here to the end of Section~\ref{sec:process} the letter $K$ denotes a degree; it has nothing to do with the cycle length $K$ of Section~\ref{sec:bounded}.

\subsection{Gluing couplings along a chain}
\begin{lemma}\label{lem:markov}
Let $\alpha_0,\dots,\alpha_m$ be laws on finite sets and, for $1\le i\le m$, let $\pi_i$ be a law on pairs with marginals $\alpha_{i-1}$ and $\alpha_i$. Then there are random variables $X_0,\dots,X_m$ on one probability space such that $(X_{i-1},X_i)$ has law $\pi_i$ for every $i$. In particular $X_i$ has law $\alpha_i$.
\end{lemma}
\begin{proof}
Let $X_0$ have law $\alpha_0$. Given $X_0,\dots,X_{i-1}$, let $X_i$ have the conditional law of the second component under $\pi_i$, given that the first one is $X_{i-1}$. If $X_{i-1}$ has law $\alpha_{i-1}$, then $(X_{i-1},X_i)$ has law $\pi_i$, and $X_i$ has law $\alpha_i$. Conclude by induction.
\end{proof}

It is essential here that the two couplings in which $X_i$ appears have \emph{exactly} the same marginal $\alpha_i$. Gao \cite[Subsection~4.4]{Gao} glues couplings in this way.

\subsection{The two biases of a step}
\begin{lemma}\label{lem:biases}
Let $0\le d<D$ be admissible and suppose that $\E_{d+a}Z_a>0$. Then the set $\mathcal N_d$ of the pairs $(F,H)$ with $F\in\Reg_d$, $H\in\Reg_{d+a}$ and $F\subset H$ is not empty, and $\E_{D-d}Z_a>0$. Let $(F,H)$ be a uniform element of $\mathcal N_d$. The distance between the law of $H$ and $\mu_{d+a}$ is $\bias_{d+a}$, and the distance between the law of $F$ and $\mu_d$ is $\bias_{D-d}$. Consequently $(d,d+a)$ is $(\bias_{d+a}+\bias_{D-d})$-nested.
\end{lemma}
\begin{proof}
For $H\in\Reg_{d+a}$, the map $F\mapsto H\setminus F$ is a bijection from the graphs $F\in\Reg_d$ contained in $H$ to the $a$-factors of $H$. So $H$ belongs to $Z_a(H)$ elements of $\mathcal N_d$. Since $\E_{d+a}Z_a>0$, the set $\mathcal N_d$ is not empty, and the law of $H$ has the density $Z_a/\E_{d+a}Z_a$ with respect to $\mu_{d+a}$. Its distance from $\mu_{d+a}$ is $\bias_{d+a}$.

For $F\in\Reg_d$, the map $H\mapsto H\setminus F$ is a bijection from the graphs $H\in\Reg_{d+a}$ that contain $F$ to the $a$-factors of the complement $F^{\mathsf c}$. So the law of $F$ has a density with respect to $\mu_d$ that is proportional to $Z_a(F^{\mathsf c})$. If $F$ has law $\mu_d$, then $F^{\mathsf c}$ has law $\mu_{D-d}$. So the mean of $Z_a(F^{\mathsf c})$ is $\E_{D-d}Z_a$; it is positive because $\mathcal N_d$ is not empty, and the distance is $\bias_{D-d}$. The last statement is Lemma~\ref{lem:nest}(i).
\end{proof}

\subsection{Small degrees}
\begin{lemma}\label{lem:small}
There are absolute constants $C$ and $N_0$ such that the following holds for every $N\ge N_0$, even or odd, and every admissible $j$ with $3\le j\le N^{1/100}$. We have $\E_jZ_a>0$, $\E_jZ_a=B_j\,(1+O(N^{-9/10}))$ and, with $q=j-1$,
\begin{equation}\label{eq:varratio}
 \frac{\E_jZ_a^2}{(\E_jZ_a)^2}=\exp\Bigl(\frac12\sum_{k\ge3}\frac1{k\,q^k}\Bigr)\bigl(1+O(N^{-2/25})\bigr),
 \qquad \bias_j\le C\,\bigl(j^{-3/2}+N^{-1/25}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
If $N$ is odd, then $j$ is even and $j\ge4$; so $a<j$ in all cases. An ordered partition of the edges of $G\in\Reg_j$ into an $a$-factor and a $(j-a)$-factor is determined by the $a$-factor. So $Z_a$ is the function that is denoted by $T$ in \BD{Section~5}, for the list $(a,j-a)$. That section treats all lists $(a_1,\dots,a_m)$ of positive integers with sum $s$, $3\le s\le N^{1/100}$, for which every $Na_i$ is even; there is no condition on the parity of $N$. Proposition~5.6 there gives the first formula of~\eqref{eq:varratio} with an unspecified error $o(1)$. We need a power of $N$, and we go through the proof for $m=2$ and $s=j$. It starts from the identity
\[
 \frac{\E_jZ_a^2}{(\E_jZ_a)^2}=\frac{|\Reg_j|\,\sum_GZ_a(G)^2}{\bigl(\sum_GZ_a(G)\bigr)^2},
\]
where $G$ runs over $\Reg_j$, and from the exact formulas
\begin{align*}
 |\Reg_j|\,(j!)^N&=(Nj-1)\df\;P_1,\\
 \sum_GZ_a(G)\,\bigl(a!\,(j-a)!\bigr)^N&=(Na-1)\df\,(N(j-a)-1)\df\;P_2,\\
 \sum_GZ_a(G)^2\,\bigl(a!\,(j-a)!\bigr)^{2N}&=\bigl(a^a(j-a)^{j-a}\bigr)^N\,I\;P_3 .
\end{align*}
Here $P_1,P_2,P_3$ are the probabilities that certain random multigraphs are simple, and $I$ is a Gaussian integral over the $2\times2$ matrices. (See the proof of \BD{Corollary~4.4} for the first two lines and \BD{Proposition~5.1} for the third.) We now give the values of these quantities, with their errors. All implicit constants are absolute.
\begin{itemize}
\item \emph{The double factorials.} By Stirling's formula, $(M-1)\df=\sqrt2\,(M/\e)^{M/2}(1+O(1/M))$ for even $M\ge2$.
\item \emph{$P_1$ and $P_2$.} By \BD{Proposition~4.3}, applied as in the proof of \BD{Corollary~4.4},
\[
 \log P_1=-\frac{j^2-1}4+O\Bigl(\frac{j^9}N\Bigr),\qquad \log P_2=-\frac{j^2-2}4+O\Bigl(\frac{j^9}N\Bigr).
\]
In particular $P_2>0$, so $\E_jZ_a>0$.
\item \emph{The integral.} \BD{Proposition~5.4} for $m=2$ is
\[
 I=j!^{\,N}\Bigl(\frac N{\e j}\Bigr)^{Nj/2}2^{3/2}\Bigl(1-\frac1q\Bigr)^{-1/2}\bigl(1+O(N^{-37/200})\bigr).
\]
The error term is not written there, but it can be read off the proof. The integral is concentrated on balls of radius $\delta=N^{-2/5}$. On these balls the exponent is quadratic up to $O(Nj^{3/2}\delta^3)=O(N^{-37/200})$. In units in which the main term is at least $1$, the other regions contribute at most $\e^{-Nj}+\e^{-N^{9/50}}$. The relative mass outside the balls of the Gaussian law that replaces the integrand is at most $4\exp(-N^{19/100}/8)$.
\item \emph{$P_3$.} By \BD{Proposition~5.5} there is an event $\mathcal T$ of probability at least $1-\exp(-N^{1/10})$ on which the averages that determine the conditional probability that the multigraph is simple are equal to their limits up to factors $1+O(N^{-1/10})$. By the proof of \BD{Proposition~5.6}, this conditional probability is $\exp(-A_0+O(j^2N^{-1/10})+O(j^9/N))$ on $\mathcal T$, where, for $m=2$ and $j=q+1$,
\[
 A_0=\frac{(j-2)^2}{2(j-1)}+\frac{(j^2-2j+2)^2}{4(j-1)^2}=\frac{(q-1)^2}{2q}+\frac{(q^2+1)^2}{4q^2}=\frac{q^2}4+\frac q2-\frac12+\frac1{2q}+\frac1{4q^2} .
\]
Since $A_0\le2N^{1/50}$, the complement of $\mathcal T$ contributes a relative error of at most $\exp(2N^{1/50}-N^{1/10}+O(1))$. So $P_3=\e^{-A_0}(1+O(N^{-2/25}))$.
\end{itemize}

\emph{The mean.} Divide the second exact formula by the first one. The powers of $N/\e$ cancel, and $P_2/P_1=\e^{1/4}(1+O(j^9/N))$. So
\begin{align*}
 \E_jZ_a&=\sqrt2\,\e^{1/4}\,\Bigl(\frac{j!}{a!\,(j-a)!}\Bigr)^N\frac{a^{Na/2}\,(j-a)^{N(j-a)/2}}{j^{Nj/2}}\Bigl(1+O\Bigl(\frac{j^9}N\Bigr)\Bigr)\\
 &=c\,\frac{W(j)}{W(a)\,W(j-a)}\Bigl(1+O\Bigl(\frac{j^9}N\Bigr)\Bigr).
\end{align*}
Here $W(a)=1$, $\e^{u/N}=1+O(1/N)$ and $j^9/N\le N^{-91/100}$.

\emph{The second moment.} Insert the three exact formulas in the identity. The factorials cancel. The double factorials and the factors of $I$ give
\[
 \frac{\sqrt2\,(Nj/\e)^{Nj/2}\,\bigl(a^a(j-a)^{j-a}\bigr)^N\,(N/(\e j))^{Nj/2}\,2^{3/2}}{4\,(N/\e)^{Nj}\,\bigl(a^a(j-a)^{j-a}\bigr)^N}=1 ,
\]
up to a factor $1+O(1/N)$. There remains $(1-\frac1q)^{-1/2}\,P_1P_3/P_2^2$. Since
\[
 -\frac{j^2-1}4+\frac{j^2-2}2-A_0=\frac{j^2-3}4-A_0=\frac{q^2}4+\frac q2-\frac12-A_0=-\frac1{2q}-\frac1{4q^2},
\]
the product of the explicit terms is
\[
 \Bigl(1-\frac1q\Bigr)^{-1/2}\exp\Bigl(-\frac1{2q}-\frac1{4q^2}\Bigr)=\exp\Bigl(\frac12\sum_{k\ge3}\frac1{k\,q^k}\Bigr),
\]
by the expansion $-\log(1-x)=\sum_{k\ge1}x^k/k$. It does not depend on $a$. As $j\le N^{1/100}$, all the errors are $O(N^{-2/25})$, the largest one being $j^2N^{-1/10}$. This proves the first formula of~\eqref{eq:varratio}.

Since $q\ge2$, we have $\sum_{k\ge3}\frac1{kq^k}\le\frac1{3q^3}\cdot\frac1{1-1/q}\le\frac2{3q^3}$. So the relative variance of $Z_a$ is at most
\[
 \exp\Bigl(\frac1{3q^3}\Bigr)\bigl(1+O(N^{-2/25})\bigr)-1=O\bigl(q^{-3}+N^{-2/25}\bigr).
\]
By the Cauchy--Schwarz inequality $\bias_j$ is at most half of its square root, and $q\ge\frac23j$.
\end{proof}

\subsection{Larger degrees}
\begin{lemma}\label{lem:large}
There are absolute constants $\omega\in(0,\frac14)$, $C$ and $N_0$ such that, for every $N\ge N_0$ and every admissible $j$ with $b\le j\le D$, we have $\E_jZ_a>0$, $\E_j|Z_a/B_j-1|\le C\,j^{-1-\omega}$ and $\bias_j\le C\,j^{-1-\omega}$.
\end{lemma}
\begin{proof}
The first bound of \BD{Theorem~3.2}, applied with $\Delta=2$, says that $X=Z_a/B_j$ satisfies $\eta:=\E_j|X-1|\le C'j^{-1-\omega}$, where $\omega\in(0,\frac14)$ and $C'$ are absolute. For $N$ large $j\ge b$ is large and $\eta\le\frac12$. Then $\theta=\E_jX\ge\frac12$, and
\[
 \bias_j=\frac12\,\E_j\Bigl|\frac X\theta-1\Bigr|\le\frac{\E_j|X-1|+|1-\theta|}{2\theta}\le\frac\eta\theta\le2\eta .\qedhere
\]
\end{proof}

Lemma~\ref{lem:small} is used for $j\le b$ and Lemma~\ref{lem:large} for $j>b$.

\begin{lemma}\label{lem:sum}
There are absolute constants $C$ and $N_0$ such that, for $N\ge N_0$ and every admissible $K$ with $3\le K\le D/2$,
\[
 2\sum_j\bias_j\le\begin{cases}C\,(K^{-1/2}+b^{-\omega})&\text{if }K\le b,\\C\,K^{-\omega}&\text{if }K>b,\end{cases}
\]
where $j$ runs over the admissible degrees with $K<j\le D-K$. The same bound holds for the sum of the numbers $\E_j|Z_a/B_j-1|$ over these $j$.
\end{lemma}
\begin{proof}
If $K>b$, Lemma~\ref{lem:large} gives $\sum_{j>K}\bias_j\le C\sum_{j>K}j^{-1-\omega}\le\frac C\omega K^{-\omega}$. If $K\le b$, the terms with $j>b$ have a sum at most $\frac C\omega b^{-\omega}$. By Lemma~\ref{lem:small} the other ones have a sum at most
\[
 C\sum_{j>K}j^{-3/2}+C\,b\,N^{-1/25}\le2C\,K^{-1/2}+C\,N^{1/200-1/25},
\]
and $N^{1/200-1/25}=N^{-7/200}\le N^{-\omega/200}\le b^{-\omega}$, because $\omega<\frac14$.

The same proof applies to $\E_j|Z_a/B_j-1|$. For $j>b$ this is the other bound of Lemma~\ref{lem:large}. For $j\le b$ put $\theta=\E_jZ_a/B_j$; then $\E_j|Z_a/B_j-1|\le2\theta\bias_j+|\theta-1|$, which is $O(j^{-3/2}+N^{-1/25})$ by Lemma~\ref{lem:small}.
\end{proof}

\subsection{Proof of Theorem \ref{thm:rate}}
Let $N\ge N_0$ and let $K$ be as in the theorem. The admissible degrees from $K$ to $D-K$ are $K,K+a,\dots,D-K$. Let $d$ and $d+a$ be two consecutive ones. By Lemmas~\ref{lem:small} and~\ref{lem:large}, $\E_{d+a}Z_a>0$. So by Lemma~\ref{lem:biases} there is a pair of random graphs with exactly the laws $\mu_d$ and $\mu_{d+a}$ for which the inclusion fails with probability at most $\bias_{d+a}+\bias_{D-d}$. By Lemma~\ref{lem:markov} these pairs can be glued. We obtain random graphs $G_d$ with exactly the laws $\mu_d$ such that
\begin{equation}\label{eq:middle}
 \sum_d\PP(G_d\not\subset G_{d+a})\le\sum_d(\bias_{d+a}+\bias_{D-d})\le2\sum_j\bias_j ,
\end{equation}
where $d$ runs over the admissible degrees with $K\le d<D-K$ and $j$ over those with $K<j\le D-K$. Indeed both $d+a$ and $D-d$ run over distinct admissible degrees $j$ with $K<j\le D-K$. If no consecutive inclusion fails, all the graphs are nested. So Lemma~\ref{lem:sum} proves the theorem, with its constant $C$. The last claim follows, because $K^{-1/2}\le K^{-\omega}$, and $b^{-\omega}\le K^{-\omega}$ if $K\le b$.\qed

\subsection{Proof of Theorem \ref{thm:chain}}
We prove a little more, which will be needed in Section~\ref{sec:order}.

\begin{proposition}\label{prop:mean}
For every $\eps>0$ there is $N_0$ such that, for every $N\ge N_0$, there are random graphs $G_d$ with exactly the laws $\mu_d$, one for each admissible $d$ from $2$ to $N-3$ if $N$ is even and from $2$ to $N-1$ if $N$ is odd, such that the \emph{expected number} of degrees $d$ with $G_d\not\subset G_{d+a}$ is at most $\eps$.
\end{proposition}
\begin{proof}
\emph{First $K$.} By Theorem~\ref{thm:rate}, or rather by~\eqref{eq:middle} and Lemma~\ref{lem:sum}, we can choose $K$, \emph{depending only on $\eps$}, such that for all $N$ large enough (so that in particular $K\le D/2$) there are random graphs $G_d$, $K\le d\le D-K$, with exactly the laws $\mu_d$ and with $\sum_d\PP(G_d\not\subset G_{d+a})\le\frac\eps2$. We take $K\ge4$ even, so that it is admissible for all $N$.

\emph{Then $N$.} The pairs $(d,d+a)$ with $2\le d<K$ admissible are fixed pairs of degrees, at most $K$ in number, and none of them is $(1,2)$. By Propositions~\ref{prop:evenbounded} ($N$ even) and~\ref{prop:oddbounded} ($N$ odd) each of them is $\frac\eps{4K}$-nested if $N$ is large enough, in terms of $\eps$ and $K$, that is, of $\eps$. By Lemma~\ref{lem:nest}(iii) the same holds for the pairs $(D-d-a,D-d)$, which lead from the degree $D-K$ to the degree $D-2=N-3$. If $N$ is odd there is one more pair, $(N-3,N-1)$, which is $0$-nested.

\emph{Gluing.} For each two consecutive degrees we now have a pair of random graphs with exactly the right laws; between $K$ and $D-K$ we take the pairs $(G_d,G_{d+a})$ of the first step. By Lemma~\ref{lem:markov} we can glue them all. The expected number of failures is at most $2K\cdot\frac\eps{4K}+\frac\eps2=\eps$.
\end{proof}

The probability that at least one inclusion fails is at most the expected number of failures. So Proposition~\ref{prop:mean} gives, for every $\eps>0$ and every $N\ge N_0(\eps)$, a chain that is nested with probability at least $1-\eps$. We may assume that the numbers $N_0(1/i)$, $i\ge1$, are strictly increasing in $i$; put $p_N=1/i$ for $N_0(1/i)\le N<N_0(1/(i+1))$. Then $p_N\to0$, and Theorem~\ref{thm:chain} is proved.\qed

\begin{remark}\label{rem:alternative}
Theorem~\ref{thm:chain} gives a second proof of a part of Theorem~\ref{thm:pair}. If $d_1\le d_2$ are both different from $1$ and $N-2$, the pair $(G_{d_1},G_{d_2})$ of the chain proves the claim. The remaining pairs follow by transitivity from $(1,3)$ and its complement $(N-4,N-2)$. This proof does not use \cite{RU}. We keep the proof of Sections~\ref{sec:unbounded} to~\ref{sec:assembly}, because it is a different argument for large degrees: it starts from graphs that are nested by construction, and compares each of them directly with the uniform law.
\end{remark}

\subsection{The excluded steps}\label{ss:side}
Let $N$ be even. By Proposition~\ref{prop:excluded}, $\PP(G_1\subset G_2)\to0$ for \emph{every} pair of random graphs with laws $\mu_1$ and $\mu_2$, and similarly for the degrees $N-3$ and $N-2$. So the chain of Theorem~\ref{thm:chain} cannot be extended to the degree $1$ or to the degree $N-2$: it would even fail with probability $1-o(1)$. But these two degrees are only excluded as neighbours of $2$ and $N-3$.

\begin{proposition}\label{prop:side}
For every $\eps>0$ there is $N_0$ such that, for every even $N\ge N_0$, there are random graphs $G_1,\dots,G_{N-2}$ with exactly the laws $\mu_1,\dots,\mu_{N-2}$ for which the expected number of false inclusions in the list
\[
 G_1\subset G_3,\qquad G_2\subset G_3\subset\dots\subset G_{N-3},\qquad G_{N-4}\subset G_{N-2}
\]
is at most $\eps$.
\end{proposition}
\begin{proof}
Take $G_2,\dots,G_{N-3}$ from Proposition~\ref{prop:mean} for $\frac\eps3$. By Proposition~\ref{prop:evenbounded} the pair $(1,3)$ is $\frac\eps3$-nested for $N$ large, and by Lemma~\ref{lem:nest}(iii) so is $(N-4,N-2)$. Given $G_2,\dots,G_{N-3}$, choose $G_1$ with its conditional law given $G_3$ in the first of these two couplings and, independently, $G_{N-2}$ with its conditional law given $G_{N-4}$ in the second one.
\end{proof}

So the degrees form a chain with one additional branch at each end.

\section{The successive process}\label{sec:process}

We prove Theorem~\ref{thm:process} and Corollary~\ref{cor:schedule}. We keep the notation of Section~\ref{sec:chain}.

If $F\in\Reg_d$ and $Z_a(F^{\mathsf c})>0$, let $\kappa_d(F,\cdot)$ be the law of $F\cup L$, where $L$ is a uniform $a$-factor of $F^{\mathsf c}$. The successive process is the Markov chain with these transition laws. If $Z_a(M_d^{\mathsf c})=0$, no step is possible, and we put $M_{d+a}=\fail$, and $\fail$ remains $\fail$; we then say that the process has stopped.

\subsection{Starting from a uniform graph: proof of Theorem \ref{thm:process}(i)}
For an admissible $d$ with $K\le d<D-K$ let $(F,H)$ be uniform in $\mathcal N_d$ as in Lemma~\ref{lem:biases}, and let $\alpha_d$ and $\beta_{d+a}$ be the laws of $F$ and $H$. By definition, given $F$, the graph $H$ has the law $\kappa_d(F,\cdot)$. Let $c_d$ be a coupling of $\mu_d$ and $\alpha_d$ for which the two graphs differ with probability $\bias_{D-d}$, and $c'_d$ a coupling of $\beta_{d+a}$ and $\mu_{d+a}$ for which they differ with probability $\bias_{d+a}$.

We construct graphs $G_d$ and $M_d$ together, for $d=K,K+a,\dots,D-K$. Let $G_K=M_K$ have the law $\mu_K$. Suppose that the construction has reached the degree $d$. Make the following four choices, each time with new randomness.
\begin{enumerate}
\item Choose $\hat F$ with its conditional law given $G_d$ in the coupling $c_d$.
\item Choose $\hat H$ with the law $\kappa_d(\hat F,\cdot)$.
\item Choose $G_{d+a}$ with its conditional law given $\hat H$ in the coupling $c'_d$.
\item If $M_d=\hat F$, put $M_{d+a}=\hat H$. Otherwise choose $M_{d+a}$ with the law $\kappa_d(M_d,\cdot)$, or put $M_{d+a}=\fail$ if the process stops.
\end{enumerate}

\emph{The laws of the $G_d$.} If $G_d$ has law $\mu_d$, then $\hat F$ has law $\alpha_d$; so $\kappa_d(\hat F,\cdot)$ is defined, $(\hat F,\hat H)$ has the law of $(F,H)$, $\hat H$ has law $\beta_{d+a}$, and $G_{d+a}$ has law $\mu_{d+a}$. By induction all these laws are exact, whether or not the preceding steps have been successful.

\emph{The law of $(M_d)$.} Given all the choices made up to the degree $d$, and $\hat F$, the conditional law of $M_{d+a}$ is $\kappa_d(M_d,\cdot)$, in both cases of (4). So $(M_d)$ is the successive process that starts from $M_K$.

\emph{Failure.} Let $\mathcal E$ be the event that $\hat F=G_d$ and $G_{d+a}=\hat H$ at every step. On $\mathcal E$ we get $M_d=G_d$ for all $d$, by induction: if $M_d=G_d$, then $M_d=\hat F$, and $M_{d+a}=\hat H=G_{d+a}$. The complement of $\mathcal E$ has probability at most
\[
 \sum_d(\bias_{D-d}+\bias_{d+a})\le2\sum_j\bias_j
\]
with the notation of~\eqref{eq:middle}. Lemma~\ref{lem:sum} finishes the proof.\qed

\subsection{Starting from the empty graph: proof of Theorem \ref{thm:process}(ii)}\label{ss:empty}
Let now $(M_d)$ be the successive process that starts from the empty graph $M_0$. We first look at hosts of very large degree. For them, the number of $a$-factors is the same up to a factor $1+o(1)$.

\begin{lemma}\label{lem:hosts}
Let $t\ge0$ be fixed. As $N\to\infty$, $Z_a(G)=(1+o(1))\,B_j$, uniformly over the admissible degrees $j$ with $D-t\le j\le D$ and over \emph{all} graphs $G\in\Reg_j$.
\end{lemma}
\begin{proof}
Let $A$ and $A'$ be the adjacency matrices of $G$ and $G^{\mathsf c}$, $\mathbf J$ the all-ones matrix and $I$ the identity matrix. Then $A=\mathbf J-I-A'$. The matrix $\frac Aj-\frac{\mathbf J}N$ vanishes on the constant vectors, and on the vectors of zero sum it acts as $-(I+A')/j$. Since $G^{\mathsf c}$ is regular of degree at most $t$, the operator norm is at most $(t+1)/j\le N^{-1/20}$ for $N$ large, and $j\ge\frac N2$. So \RU{Theorem~7} applies, with the constants $c_0=\frac12$ and $\delta=\frac1{20}$. It gives $Z_a(G)=(1+o(1))\,B_j\,\e^{-u/N}$ uniformly, for even and for odd $N$.
\end{proof}

\begin{proposition}\label{prop:start}
For every $\eps>0$ there is $K_0$ such that, for every $K\ge K_0$ and all $N\ge N_0(K,\eps)$ with $NK$ even, $M_K$ is within $\eps$ of $\mu_K$.
\end{proposition}
\begin{proof}
Let $r=K/a$, which is an integer. For $i\ge1$ let $U_i$ be the uniform law on the sequences $(L_1,\dots,L_i)$ of pairwise disjoint $a$-factors of $K_N$, and let $S_i$ be the law of the first $i$ of the $a$-factors chosen successively. Then $S_1=U_1$. We fix $K$ and let $N\to\infty$, and we show that $\TV(S_r,U_r)\to0$.

Let $1\le i<r$ and $G=L_1\cup\dots\cup L_i$. Choose $(L_1,\dots,L_i)$ with the law $U_i$ and then $L_{i+1}$ uniformly among the $a$-factors of $G^{\mathsf c}$. The law $U_{i+1}$ is obtained in the same way, if the first $i$ factors are chosen with the density $Z_a(G^{\mathsf c})/\E_{U_i}Z_a(G^{\mathsf c})$ with respect to $U_i$. So
\[
 \TV(S_{i+1},U_{i+1})\le\TV(S_i,U_i)+\tfrac12\,\E_{U_i}\Bigl|\frac{Z_a(G^{\mathsf c})}{\E_{U_i}Z_a(G^{\mathsf c})}-1\Bigr| .
\]
The degree of $G^{\mathsf c}$ is $D-ia\ge D-K$. By Lemma~\ref{lem:hosts}, $Z_a(G^{\mathsf c})$ is equal to a number that does not depend on $G$, up to a factor $1+o(1)$ that is uniform in $G$. So the last term tends to $0$. As $r$ is fixed, $\TV(S_r,U_r)\to0$.

Finally, by \RU{Theorem~6(ii)} with $\Delta=2$, applied to the list $(a,\dots,a)$ with $r$ entries, the union of a sequence with law $U_r$ is within $\frac\eps2$ of $\mu_K$ if $K$ is at least a constant that depends only on $\eps$, and $N\ge K+1+b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:process}(ii)]
We may assume that $\eps\le1$. By Proposition~\ref{prop:start} there is $K_0$ such that, for every $K\ge K_0$ and $N\ge N_0(K,\eps)$, $M_K$ is within $\frac\eps2$ of $\mu_K$; we also take $K_0$ so large that $2CK_0^{-\omega}\le\frac\eps2$, where $2CK^{-\omega}$ is the bound of Theorem~\ref{thm:rate}. Choose $G_K$ with law $\mu_K$, together with $(M_0,\dots,M_K)$, such that $\PP(M_K\ne G_K)\le\frac\eps2$. Then continue with the steps (1) to (4) above. As before, the graphs $G_d$ have exactly the laws $\mu_d$, and $(M_d)$ is the successive process that starts from the empty graph. If $M_K=G_K$ and the event $\mathcal E$ holds, then $M_d=G_d$ for all $d$. This fails with probability at most $\frac\eps2+\frac\eps2$.
\end{proof}

\subsection{A random factorization: proof of Corollary \ref{cor:schedule}}\label{ss:factorization}
We compare the first factors of a uniform ordered factorization of $K_N$ with factors chosen successively. For even $N$ this comparison is \OF{Theorem~B}; the corresponding statement for Latin squares is \cite[Corollary~5.3]{Mira}. For a fixed number $K$ of remaining degrees, which is the case that we need, the proof in \cite{OF} uses in addition a theorem of Gao \cite{Gao}. We give another argument, which does not need it, and which covers odd $N$ as well.

Let $T(G)$ be the number of ordered partitions of a regular graph $G$ into $a$-factors, and for an admissible $s\ge a$ put
\[
 M^*_s=c^{\,s/a-1}\,W(s)\,\e^{us/(aN)} .
\]
For even $N$ we have $T=\Col$, and $M^*_s$ is the number $M_s$ of Section~\ref{sec:unbounded}. By \RU{Theorem~6} with $\Delta=2$, applied to the lists $(a,\dots,a)$, the following holds.
\begin{enumerate}
\item[(a)] $T(K_N)=(1+o(1))\,M^*_D$ as $N\to\infty$.
\item[(b)] For every $\eta>0$ there is $D_0$ such that $\E_s|T/M^*_s-1|\le\eta$ for all $N$ and all admissible $s$ with $D_0\le s\le N-1-b$.
\end{enumerate}

\begin{proposition}\label{prop:compare}
For every $\eps>0$ there is $K_0$ such that, for every $K\ge K_0$ and all $N\ge N_0(K,\eps)$ with $NK$ even, the following two laws on sequences of $(D-K)/a$ graphs are at distance at most $\eps$: the law $P$ of the first $(D-K)/a$ members of a uniform ordered partition of $K_N$ into $a$-factors, and the law $Q$ of $(D-K)/a$ factors chosen successively.
\end{proposition}
\begin{proof}
For a sequence $\ell$ of $(D-K)/a$ pairwise disjoint $a$-factors, and an admissible $j$ with $K\le j\le D$, let $R_j$ be the $j$-regular graph that remains when the first $(D-j)/a$ members of $\ell$ are removed from $K_N$. So $R_D=K_N$. Then
\[
 P(\ell)=\frac{T(R_K)}{T(K_N)},\qquad Q(\ell)=\prod_{K<j\le D}\frac1{Z_a(R_j)},
\]
where $j$ runs over admissible degrees, here and below. The process may stop before its end; this has probability $0$ under $P$. Put $g=P/Q$, and $g=0$ if the process stops. Then $\TV(P,Q)=\E_Q(1-g)^+$. So it suffices to find a \emph{lower} bound for $g$ that holds with high probability under $Q$.

Put $X_j=Z_a(R_j)/B_j$. By~\eqref{eq:Bj} the product of the $B_j$ telescopes:
\[
 \prod_{K<j\le D}B_j=c^{(D-K)/a}\,\frac{W(D)}{W(K)}\,\e^{u(D-K)/(aN)}=\frac{M^*_D}{M^*_K} .
\]
Therefore
\[
 g=\frac{M^*_D}{T(K_N)}\cdot\frac{T(R_K)}{M^*_K}\cdot\prod_{K<j\le D-K}X_j\cdot\prod_{D-K<j\le D}X_j .
\]
Let $0<\eta\le\frac12$. We show that, if $K\ge K_0(\eta)$ and $N\ge N_0(K,\eta)$, each of the four factors is at least $1-\eta$, except on an event of $Q$-probability at most $3\eta$.

\emph{First factor.} This is (a).

\emph{Fourth factor.} It has $K/a$ terms, and each of them is $1+o(1)$ by Lemma~\ref{lem:hosts}, for every $\ell$.

\emph{Second and third factors.} Under $Q$ the graph $R_j$ is the complement of the graph $M_{D-j}$ of the successive process that starts from the empty graph. By Theorem~\ref{thm:process}(ii) we may suppose that $M_d=G_d$ for all admissible $d$ with $K\le d\le D-K$, except with probability $\eta$, where $G_d$ has the law $\mu_d$. Then $R_j=G_{D-j}^{\mathsf c}$ for $K\le j\le D-K$, and this graph has the law $\mu_j$. By (b) and Markov's inequality, $|T(G_{D-K}^{\mathsf c})/M^*_K-1|\le\eta$ except with probability $\eta$, if $K$ is at least the number $D_0$ of (b) for $\eta^2$. By Lemma~\ref{lem:sum},
\[
 \E\sum_{K<j\le D-K}\Bigl|\frac{Z_a(G_{D-j}^{\mathsf c})}{B_j}-1\Bigr|=\sum_{K<j\le D-K}\E_j\Bigl|\frac{Z_a}{B_j}-1\Bigr|\le2C\,K^{-\omega}\le\eta^2
\]
if $K$ is large. So this sum is at most $\eta$, except with probability $\eta$. Since $\prod_jx_j\ge1-\sum_j|x_j-1|$ for nonnegative numbers $x_j$ with $\sum_j|x_j-1|\le1$, the third factor is then at least $1-\eta$.

So $g\ge(1-\eta)^4\ge1-4\eta$ except with probability $3\eta$, and $\TV(P,Q)\le7\eta$. Take $\eta=\min(\frac\eps7,\frac12)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:schedule}]
By Proposition~\ref{prop:compare} with $\frac\eps2$, for $K$ large and $N\ge N_0(K,\eps)$ there is a coupling of a uniform ordered partition $(F_1,\dots,F_{D/a})$ of $K_N$ into $a$-factors with a sequence $(L_i)$ of $(D-K)/a$ factors chosen successively, such that $F_i=L_i$ for all $i\le(D-K)/a$ with probability at least $1-\frac\eps2$. Theorem~\ref{thm:process}(ii) for $\frac\eps2$ gives a coupling of $(L_i)$ with the chain $(G_d)$ such that, with probability at least $1-\frac\eps2$, $G_d=L_1\cup\dots\cup L_{d/a}$ for all admissible $d$ with $K\le d\le D-K$. Glue the two couplings along $(L_i)$ by Lemma~\ref{lem:markov}.
\end{proof}

\section{Regular graphs ordered by inclusion}\label{sec:order}

Recall that
\[
 \Deg_N=\{2,3,\dots,N-3\}\ \text{ for even }N,\qquad \Deg_N=\{2,4,\dots,N-1\}\ \text{ for odd }N .
\]
For $d\in\Deg_N$, other than the last element, let $d^+$ be the next element of $\Deg_N$. Let $\eps>0$. By Proposition~\ref{prop:mean}, for $N\ge N_0(\eps)$ there are random graphs $G_d$, $d\in\Deg_N$, with exactly the laws $\mu_d$, such that the number $J$ of degrees $d$ with $G_d\not\subset G_{d^+}$ satisfies
\begin{equation}\label{eq:J}
 \E J\le\eps .
\end{equation}
The results of this section follow from the existence of these graphs. For the degrees $1$ and $N-2$ we also use Theorem~\ref{thm:pair} and Proposition~\ref{prop:excluded}.

\subsection{Proof of Theorem \ref{thm:lym}(i)}
Let $\cA$ be a family without $k+1$ nested graphs, as in the theorem. Cut the sequence $(G_d)_{d\in\Deg_N}$ at the $J$ places where $G_d\not\subset G_{d^+}$. We obtain $J+1$ pieces, and inside each piece the graphs are nested. They are strictly nested, since their degrees are different. So each piece contains at most $k$ elements of $\cA$, and
\[
 \#\{d\in\Deg_N:\ G_d\in\cA\}\le k\,(J+1) .
\]
Take the expectation. As $G_d$ is uniform in $\Reg_d$, the left side becomes $\sum_d|\cA\cap\Reg_d|/|\Reg_d|$. By~\eqref{eq:J} the right side is at most $k(1+\eps)$. The number $N_0(\eps)$ does not depend on $k$.\qed

\subsection{The degrees \texorpdfstring{$1$ and $N-2$}{1 and N-2}: proof of Theorem \ref{thm:lym}(ii)}\label{ss:sharp}
Let $N$ be even.

\emph{Upper bound.} Let $\cA$ be an antichain of regular graphs with degrees from $1$ to $N-2$, and let $x_d=|\cA\cap\Reg_d|/|\Reg_d|$. By~(i) with $\frac\eps2$ in place of $\eps$ we have $\sum_{d\in\Deg_N}x_d\le1+\frac\eps2$ for $N$ large. The pair $(1,N-2)$ is not excluded in Theorem~\ref{thm:pair}. So, for $N$ large, there are random graphs $G\subset H$, except with probability $\frac\eps2$, with the laws $\mu_1$ and $\mu_{N-2}$. If $G\subset H$, then at most one of the two graphs is in $\cA$. Hence
\[
 x_1+x_{N-2}=\E\bigl[\ind{G\in\cA}+\ind{H\in\cA}\bigr]\le1+\PP(G\not\subset H)\le1+\tfrac\eps2 .
\]
Add the two inequalities.

\emph{Lower bound.} Let $\cA$ consist of all perfect matchings on $[N]$ and of all $2$-regular graphs on $[N]$ that contain no perfect matching. This is an antichain. A $2$-regular graph that contains a perfect matching has no odd cycle, and by the proof of Proposition~\ref{prop:excluded} the proportion of these graphs in $\Reg_2$ tends to $0$. So the sum of $\cA$ is $1+1-o(1)$.\qed

\subsection{Proof of Corollary \ref{cor:sperner}}
Each set $\Reg_d$ is an antichain. Put $w=\max_d|\Reg_d|$. Let $\cA$ be an antichain of regular graphs on $[N]$. If it contains the empty graph or the complete graph, it has only one element. Otherwise, by Theorem~\ref{thm:lym}(i) for $k=1$, it has at most
\[
 \sum_{d\in\Deg_N}|\cA\cap\Reg_d|\le w\sum_{d\in\Deg_N}\frac{|\cA\cap\Reg_d|}{|\Reg_d|}\le(1+\eps)\,w
\]
elements with degrees in $\Deg_N$, if $N\ge N_0(\eps)$. For odd $N$ there are no others. For even $N$ there remain the degrees $1$ and $N-2$, with at most $|\Reg_1|+|\Reg_{N-2}|=2|\Reg_1|$ elements. They are negligible:

\begin{lemma}\label{lem:one}
For $N=2n\ge4$ we have $|\Reg_1|\,2^n\le N^2\,|\Reg_2|$.
\end{lemma}
\begin{proof}
A perfect matching of $[N]$ is obtained from exactly $2^nn!$ orderings of $[N]$, by joining the elements with the numbers $2i-1$ and $2i$. So $|\Reg_1|\,2^nn!=N!$. A Hamilton cycle on $[N]$ is obtained from exactly $2N\le N^2$ orderings. Since Hamilton cycles are $2$-regular, $N!\le N^2|\Reg_2|$. Hence $|\Reg_1|\,2^n\le|\Reg_1|\,2^nn!=N!\le N^2\,|\Reg_2|$.
\end{proof}

\noindent So $2|\Reg_1|\le2N^22^{-N/2}|\Reg_2|\le\eps w$ for $N$ large, and $\cA$ has at most $(1+2\eps)w$ elements.\qed

\subsection{Chains, and families without \texorpdfstring{$k+1$}{k+1} nested graphs}
The following statements are not part of the formal verification.

By the theorem of Dilworth \cite{Dilworth} and Corollary~\ref{cor:sperner}, the set of all regular graphs on $[N]$, ordered by inclusion, can be partitioned into $(1+o(1))\max_d|\Reg_d|$ chains.

\begin{proposition}\label{prop:families}
As $N\to\infty$, uniformly in $k\ge1$, a family of regular graphs on $[N]$, of any degrees, without $k+1$ nested graphs has at most $(1+o(1))\,\Sigma_k$ elements, where $\Sigma_k$ is the sum of the $k$ largest of the numbers $|\Reg_d|$, $0\le d\le N-1$, $Nd$ even (of all of them, if $k$ is larger than their number).
\end{proposition}
\begin{proof}
Write $w_1\ge w_2\ge\cdots$ for the numbers $|\Reg_d|$, $d\in\Deg_N$, in decreasing order, and $w_i=0$ if $i>|\Deg_N|$. Let $\cA$ be such a family, and let $x_i\in[0,1]$ be the proportion of the graphs of the $i$-th of these sets that belong to $\cA$, with $x_i=0$ for $i>|\Deg_N|$. By Theorem~\ref{thm:lym}(i), $\sum_ix_i\le k(1+\eps)$ for $N\ge N_0(\eps)$. Since $w_i\le w_k$ for $i>k$ and $w_i\ge w_k$ for $i\le k$,
\begin{align*}
 \sum_ix_iw_i-\sum_{i\le k}w_i&=\sum_{i>k}x_iw_i-\sum_{i\le k}(1-x_i)w_i\\
 &\le w_k\Bigl(\sum_{i>k}x_i-\sum_{i\le k}(1-x_i)\Bigr)=w_k\Bigl(\sum_ix_i-k\Bigr)\le\eps\,k\,w_k\le\eps\sum_{i\le k}w_i .
\end{align*}
So $\cA$ has at most $(1+\eps)(w_1+\dots+w_k)\le(1+\eps)\Sigma_k$ elements with degrees in $\Deg_N$. There are at most two graphs of degree $0$ or $N-1$ and, for even $N$, $2|\Reg_1|$ graphs of degree $1$ or $N-2$. By Lemma~\ref{lem:one}, and since $|\Reg_2|\to\infty$, all these together are at most $\eps|\Reg_2|\le\eps\Sigma_k$ in number, for $N$ large.
\end{proof}

\subsection{Increasing sets: proof of Corollary \ref{cor:drops}}
Let $\cQ$ be increasing. If $G_d\in\cQ$ and $G_{d^+}\notin\cQ$, then $G_d\not\subset G_{d^+}$. So
\[
 \mu_d(\cQ)-\mu_{d^+}(\cQ)\le\PP(G_d\in\cQ,\ G_{d^+}\notin\cQ)\le\PP(G_d\not\subset G_{d^+}) .
\]
The right side is not negative. Sum over $d$: the sum of the corollary is at most $\E J\le\eps$.\qed

For even $N$ the degrees $1$ and $N-2$ have to be excluded here too. Let $\cQ$ be the set of the graphs on $[N]$ that have a perfect matching. Then $\mu_1(\cQ)=1$, while $\mu_2(\cQ)\to0$ by Proposition~\ref{prop:excluded}. For the other end, let $\cQ'$ be the set of the graphs whose complement has no perfect matching. It is increasing, $\mu_{N-3}(\cQ')\to1$ and $\mu_{N-2}(\cQ')=0$.

\begin{remark}
One event of small probability serves for all increasing sets at once. Let $(G_d)$ be the chain of Theorem~\ref{thm:chain}, and for an increasing set $\cQ$ let $\tau_\cQ$ be the first $d\in\Deg_N$ with $G_d\in\cQ$, or $\infty$ if there is none. If the chain is nested, then $\{\tau_\cQ\le d\}=\{G_d\in\cQ\}$ for all $d\in\Deg_N$ and \emph{all} $\cQ$. So $|\PP(\tau_\cQ\le d)-\mu_d(\cQ)|\le p_N$ for all $d\in\Deg_N$ and all increasing sets $\cQ$.
\end{remark}

\section{Remarks and questions}\label{sec:remarks}

\begin{enumerate}
\item \emph{Speed.} Theorem~\ref{thm:rate} gives a speed away from the ends, and only an upper bound for the probability of failure. We do not know how fast $p_N$ can tend to $0$ in Theorem~\ref{thm:chain}. What is missing is a speed for two consecutive \emph{bounded} degrees. For these, a rate for a fixed bound on the lengths of the cycles in the weights of Section~\ref{sec:bounded} would not suffice, since~\eqref{eq:var} requires that this bound tend to infinity.

\item \emph{The optimal coupling.} If $G_1\subset G_2$, then $G_2$ has a $d_1$-regular spanning subgraph. So $\PP(G_1\subset G_2)$ is at most the probability $\sigma$ that $G_2$ has one. For $N$ even and $(d_1,d_2)=(1,2)$ this bound is attained, by choosing a uniform perfect matching of $G_2$ whenever there is one, and $\sigma\to0$. We computed the largest value of $\PP(G_1\subset G_2)$ exactly, by a maximum flow between isomorphism classes, in the following cases: $(2,3)$ for $N=6,8,10$, $(3,4)$ for $N=8$ and $(2,4)$ for $N=7,8,9$. In each of them it is $1$, which is also the value of $\sigma$. Is $\sigma$ attained for all large $N$, at least for bounded degrees? These small cases are not evidence about large $N$.

\item \emph{A chain that never fails?} By Lemmas~\ref{lem:nest}(iii) and~\ref{lem:markov} the values just mentioned give, for $N=6,7,8,9$, a chain as in Theorem~\ref{thm:chain} that is nested with probability~$1$. For these $N$ the inequality of Theorem~\ref{thm:lym}(i) holds with the bound $k$, and for $N=7$ and $N=9$, where no degree is missing, the largest size of an antichain of regular graphs is exactly $\max_d|\Reg_d|$. Does such a chain exist for every $N\ge6$? Is $\max_d|\Reg_d|$ always the largest size of an antichain of regular graphs on $[N]$?

\item \emph{The successive process at bounded degrees.} In Theorem~\ref{thm:process}(ii) the degree $K$ is large. For bounded degrees the union of the matchings chosen successively is not close to a uniform regular graph in general: for even $N$ and $d=2$ it has no odd cycle. So the chain of Theorem~\ref{thm:chain} cannot be the successive process from the beginning.

\item \emph{The random graph process.} The conjecture of Behague, Il'kovi\v c and Montgomery \cite[Conjecture~1.3]{BIM} described in Subsection~\ref{ss:known} is of another kind: it compares a regular graph of one given degree with the random graph process. \emph{We do not prove this conjecture, nor any case of it.}

\item \emph{Direct steps of larger size.} For bounded degrees and odd $N$ we pass through $N+1$ vertices. One could try to remove a $2$-factor at once, with weights of the same kind as in Section~\ref{sec:bounded}. This requires the second moment of the weighted number of $2$-factors; for the unweighted numbers of factors see \cite{AH}.

\item \emph{Odd $N$.} In Corollary~\ref{cor:oddlarge} we use Hamilton cycles. The unions of the first $j$ factors of a uniform ordered partition of $K_N$ into $2$-factors can be used in the same way, by \RU{Theorem~6} and the proof of Proposition~\ref{prop:colours}. This is the route of the formal proof.

\item \emph{Another route for two large degrees.} \RU{Theorem~2(ii)} couples a uniform pair of disjoint regular graphs, of degrees $d_1$ and $d_2-d_1$, and its union with uniform regular graphs, for even and for odd $N$. So for every $\eps>0$ there is $K$ such that, for every $N$, all pairs with $K\le d_1\le d_2\le N-1-K$ are $\eps$-nested. This contains Corollaries~\ref{cor:evenlarge} and~\ref{cor:oddlarge} and Proposition~\ref{prop:oddslow}, and it also follows from Theorem~\ref{thm:rate}.
\end{enumerate}

\section{Formal verification}\label{sec:formal}

\subsection{What is verified}
Theorems~\ref{thm:chain}, \ref{thm:pair} and~\ref{thm:lym}, Corollaries~\ref{cor:sperner} and~\ref{cor:drops}, and Theorem~\ref{thm:rate} with the bound $2C\,K^{-\omega}$, have been proved in Lean~4 with the library Mathlib (version \leanversion{} of both).

\emph{The chain.} The statements are in the namespace \leanname{RegularChain}; the name of each proof is given in parentheses. A \emph{coupling} is a law on the families of graphs $(G_d)$, one for each degree $d$ with $Nd$ even in an interval, for which the law of each $G_d$ is exactly the uniform law on the $d$-regular graphs.

{\sloppy
\begin{itemize}
\raggedright
\item \leanname{ChainEven} (\leanname{chainEven}): for every $\eps>0$ there is $N_0$ such that, for every even $N\ge N_0$, the sets of $d$-regular graphs, $2\le d\le N-3$, are not empty, and there is a coupling for these degrees under which all the inclusions $G_d\subset G_{d'}$, $d\le d'$, hold at the same time with probability at least $1-\eps$.
\item \leanname{ChainOdd} (\leanname{chainOdd}): the same for odd $N$ and the even degrees from $2$ to $N-1$.
\item \leanname{ChainMiddle} (\leanname{chainMiddle}): there are absolute constants $C,\omega>0$ and $N_0$ such that, for $N\ge N_0$ and $3\le K\le(N-1)/2$ with $NK$ even, there is such a coupling for the degrees from $K$ to $N-1-K$ with a probability of failure at most $C\,K^{-\omega}$.
\end{itemize}
\par}

\noindent The form of Theorem~\ref{thm:chain} with one sequence $p_N\to0$ is also proved (\leanname{chainEven_sequence}, \leanname{chainOdd_sequence}).

\emph{The order by inclusion.} The statements are in the namespace \leanname{RegularSperner}. They are in the form printed here, for every $\eps>0$ and $N\ge N_0(\eps)$.

{\sloppy
\begin{itemize}
\raggedright
\item \leanname{MeanChain} (\leanname{meanChain}): Proposition~\ref{prop:mean}.
\item \leanname{LYMChains} (\leanname{lymChains}) and \leanname{LYM} (\leanname{lym}): Theorem~\ref{thm:lym}(i), for every $k\ge1$ with $N_0$ independent of $k$, and for antichains.
\item \leanname{LYMAll} (\leanname{lymAll}) and \leanname{LYMAllSharp} (\leanname{lymAllSharp}): the two halves of Theorem~\ref{thm:lym}(ii).
\item \leanname{Sperner} (\leanname{sperner}): Corollary~\ref{cor:sperner}, for regular graphs of all degrees from $0$ to $N-1$.
\item \leanname{SmallDrops} (\leanname{smallDrops}): Corollary~\ref{cor:drops}.
\end{itemize}
\par}

\noindent Lemma~\ref{lem:one}, and the fact that a random $2$-regular graph contains a perfect matching with probability $o(1)$, are proved on the way (\leanname{one_le_two}, \leanname{prob_matched}). Three remarks are also proved: the set of all regular graphs whose degrees belong to a set of $k$ elements of $\Deg_N$ has no $k+1$ nested members and attains the sum $k$ (\leanname{union_of_levels}), the largest of the sets $\Reg_d$ is an antichain (\leanname{exists_antichain_largestLevel}), and the probability of having a perfect matching decreases by $1-o(1)$ from degree $1$ to degree $2$ (\leanname{drop_one_two}).

\emph{Two degrees.} The statement of Theorem~\ref{thm:pair} is \leanname{NestedGraphs.NestedAll} and the proof is \leanname{NestedGraphs.nestedAll}: for every $\eps>0$ there is $N_0$ such that, for all $N\ge N_0$ and all $d_1\le d_2\le N-1$ with $Nd_1$, $Nd_2$ even and $(d_1,d_2)\ne(1,2),(N-3,N-2)$, both sets of regular graphs are non-empty and $(d_1,d_2)$ is nested. In this section ``nested'' means: there is a law on the pairs of graphs with marginals $\mu_{d_1}$ and $\mu_{d_2}$ that gives probability at least $1-\eps$ to the event $G_1\subset G_2$.

Three partial statements are also given separately. Their names are in the namespace \leanname{RandomUnions}, and the name of each proof is given in parentheses.

{\sloppy
\begin{itemize}
\raggedright
\item \leanname{ColoursOfComplete} (\leanname{coloursOfComplete}): for every $\eps>0$ there is $D_0$ such that, for every even $N$ and every set $J$ of colours with $D_0\le|J|\le N-1-D_0$, the union of the matchings with numbers in $J$, in a uniform ordered one-factorization of $K_N$, is within $\eps$ of $\mu_{|J|}$. This contains Proposition~\ref{prop:colours}.
\item \leanname{NestedRegular} (\leanname{nestedRegular}): for every $\eps>0$ there is $K$ such that, for every even $N$, all $(d_1,d_2)$ with $d_1<d_2\le N-1$, $d_2\ge K$ and $N-1-d_1\ge K$ are nested.
\item \leanname{NestedRegularOdd} (\leanname{nestedRegularOdd}): for every $\eps>0$ there is $N_0$ such that, for every odd $N\ge N_0$, all pairs of even degrees with $b\le d_1<d_2\le N-1-b$ are nested, where $b=\lfloor N^{1/200}\rfloor$.
\end{itemize}
\par}

These proofs contain no unproved hypothesis: what they need from \cite{BD} and \cite{RU} is taken from the formal developments of these articles. \leanaxioms{} \leanavailability{} \leanaudit{}

\subsection{Differences between the two proofs}\label{ss:differences}
\emph{The chain.} The formal proof follows Section~\ref{sec:chain}, with these differences.
\begin{itemize}
\item \emph{Small degrees.} Lemma~\ref{lem:small} is proved for $j\le N^{1/200}$ only, which suffices, and with upper bounds in place of the formula~\eqref{eq:varratio}: the explicit terms are bounded by $(j-1)^{-3}$, and the mean of $|Z_a/B-1|$ by $64\,j^{-3/2}$, where $B$ is a number that depends only on $N$, $j$ and $a$.
\item \emph{One bound for all degrees.} In the range $j\le N^{1/200}$ the error $N^{-1/25}$ is at most $j^{-8}$. So the sum of Lemma~\ref{lem:sum} needs no distinction of cases, and only the bound $2C\,K^{-\omega}$ is obtained.
\item \emph{A step.} The distances of Lemma~\ref{lem:biases} are not computed. They are bounded by means of the deviations of $Z_a$ from explicit numbers.
\item \emph{The ends.} The bounded degrees, at both ends, are treated by the formal version of Theorem~\ref{thm:pair} and not by Propositions~\ref{prop:evenbounded} and~\ref{prop:oddbounded} and complements.
\end{itemize}
For the consequences the formal proof follows Section~\ref{sec:order}. The probability that a random $2$-regular graph has no odd cycle is bounded by the method described below for short cycles, without Poisson laws.

\emph{Two degrees.} The formal proof has the same plan as the text: reduction to small steps by transitivity and complements, unions of matchings for large degrees, removal of a perfect matching with the weights~\eqref{eq:rk} for bounded degrees, and deletion of a vertex for odd $N$. It differs from the text in the following points.
\begin{itemize}
\item \emph{Short cycles.} No Poisson law appears, and Lemmas~\ref{lem:poisson}, \ref{lem:cycles} and~\ref{lem:two} are not used. For pairings with coloured points, the means of the sums over lists of pairwise disjoint short cycles satisfy an exact recursion: one chooses the first cycle and removes its points. This gives their limits. Bonferroni's inequalities then give the limit of the mean of the product of the weights of the cycles, on the event that there are at most $R$ cycles of length at most $K$; the pairings in which two different short cycles share a point are shown to be negligible. So the truncation concerns the total number of short cycles and not each length separately. Loops and double edges are treated as cycles of weight $0$.
\item \emph{The overlap of two matchings.} In Lemma~\ref{lem:overlap} the numbers $t_i$ of~\eqref{eq:ti} are written exactly as a constant times the probabilities of a negative binomial distribution, with parameters $\frac{(s-2)N+1}2$ and $(s-1)^{-2}$, times the factor $\binom{2l}l4^{-l}$ with $l=\frac N2-i$. The mean and the variance of this distribution and Chebyshev's inequality replace the three zones and the Gaussian approximation; Stirling's formula is still used, for the normalising constant and for the last factor. The window $|2i-\frac Ns|\le N^{3/5}$ is replaced by $|2i-\frac Ns|\le\delta N$ with a small constant $\delta$, and only the upper bound for $\E Z^2/(\E Z)^2$ is proved.
\item \emph{Part (b) of Proposition~\ref{prop:weight}.} Instead of showing that $h(F)$ has the same limit for all graphs $F$ with few short cycles (Lemma~\ref{lem:added}), the formal proof computes the first two moments of $h(F)$ for a random $F$. The second one is a mean over $F$ and two independent perfect matchings, and its limit is obtained as above, with three colours.
\item \emph{Part (c), the chains and Proposition~\ref{prop:oddbounded}.} These are replaced by one step for graphs in which the neighbours of one vertex $v$ are numbered. For fixed $s\ge3$ and even $N$, the uniform laws on the pairs formed by a regular graph and a numbering of the neighbours of $v$, for the degrees $s-1$ and $s$, are coupled in such a way that, with probability at least $1-\eps$, the first graph is contained in the second and its numbering is the restriction of the other one. By the overlap of two matchings this holds for some vertex $v$, by an average over the vertices, and then for every vertex, by symmetry. Since both marginals are exactly uniform, such steps are composed by transitivity, without an induction on the error along a chain.
\item \emph{The pair $(1,3)$.} It is deduced from the pair $(2,3)$: if $F\subset G$ are regular of degrees $2$ and $3$, then $G\setminus F$ is a perfect matching of $G$. So a random $3$-regular graph has a perfect matching with probability $1-o(1)$, and one concludes as in the case $a=1$ of Proposition~\ref{prop:evenbounded}. The pairs $(1,t)$ with $t>3$ bounded follow by transitivity.
\item \emph{Large $d_2$ and bounded $d_1$, for even $N$.} These pairs are treated by means of a uniform list of one $d_1$-factor and perfect matchings, with \RU{Theorem~6}, instead of Proposition~\ref{prop:evenbounded} and transitivity.
\item \emph{Odd $N$.} The edges added after the deletion of $v$ are not chosen at random: the neighbours of $v$ are numbered, and those with the numbers $2k-1$ and $2k$ are joined. For bounded degrees the numbering comes from the step described above, applied twice on $N+1$ vertices to pass from $s$ to $s+2$. For slowly growing degrees (Proposition~\ref{prop:oddslow}) the number of a neighbour $u$ is the number of the matching containing $uv$ in the one-factorization of the complete graph on $N+1$ vertices. For large degrees the formal proof uses a uniform partition of $K_N$ into $2$-factors in place of a Hamiltonian decomposition.
\end{itemize}

\subsection{What is not verified}
The following has not been formalized, or not in the form in which it is printed.
\begin{itemize}
\item Theorem~\ref{thm:process} and Corollary~\ref{cor:schedule}, that is, the comparison of the chain with the successive process and with a random factorization of $K_N$, and the rest of Section~\ref{sec:process}.
\item The partition of the regular graphs into chains and Proposition~\ref{prop:families}, on families without $k+1$ nested graphs; what is said after the proof of Corollary~\ref{cor:drops} about the degrees $N-3$ and $N-2$, and the remark that follows it; and Proposition~\ref{prop:side}.
\item The finer bound of Theorem~\ref{thm:rate} for $K\le b$, and the formula~\eqref{eq:varratio}.
\item Proposition~\ref{prop:excluded} in the form in which it is stated, for all couplings and for both pairs. What is verified is the fact on which it rests: a random $2$-regular graph contains a perfect matching with probability $o(1)$.
\item Subsection~\ref{ss:known}, including Table~\ref{tab:known}, the deductions from the results of other authors, and what is said there about novelty.
\item The remarks and questions of Section~\ref{sec:remarks}, including the numerical values.
\item The intermediate statements that the formal proof avoids, as described in Subsection~\ref{ss:differences}: in particular Lemmas~\ref{lem:poisson}, \ref{lem:cycles}, \ref{lem:two}, \ref{lem:added} and~\ref{lem:transfer}, the exact limit in Lemma~\ref{lem:overlap}, and Corollary~\ref{cor:oddlarge} with Hamilton cycles.
\end{itemize}
A formal proof of a theorem does not certify the text, which has to be read on its own.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The ideas, the proofs, the text and the formalization in Lean are due to Claude Opus~5.6 (Anthropic), used through Claude Code, with the following exception. The idea that the errors of consecutive steps have a convergent sum, so that all degrees can be coupled at once, was proposed for even~$N$ in an unpublished research note on the author's earlier articles, which was written with Astra~6.3.

\emph{Version 1.} The proof on which Sections~\ref{sec:bounded} to~\ref{sec:assembly} are based was also checked by a separate AI agent. Another one then checked a complete draft of version~1. It found no error in the proofs, but it found errors in the account of earlier work. These have been corrected after a comparison with the arXiv versions of the articles cited, also made by an AI agent. The corrected account was then checked again by another AI agent, against notes on these articles and not against the articles themselves.

\emph{Version 2.} The proofs of Sections~\ref{sec:chain} to~\ref{sec:order} were checked line by line by the AI agent that wrote the present text, which was not the one that had found them. Theorem~\ref{thm:process}, Corollary~\ref{cor:schedule} and the few other statements that are listed at the end of Section~\ref{sec:formal} are not confirmed by a formal proof. An independent reading of Sections~\ref{sec:chain} to~\ref{sec:order} was then made by another AI agent (Claude), not by a human expert. It found no error. It pointed out that the proofs of Theorem~\ref{thm:process}(ii) and Corollary~\ref{cor:schedule} for even~$N$ depended on a theorem of Gao that was not mentioned. Subsections~\ref{ss:empty} and~\ref{ss:factorization} were then rewritten, without this theorem. They were read again in their present form by the same agent, which found no error.

The earlier articles by the author that are used here were also produced with the help of AI systems, and each contains its own declaration. The author directed the work. No independent expert has reviewed the paper.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}